\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.08in]{geometry}
\usepackage{microtype,hyperref}
\hypersetup{colorlinks=true,citecolor=blue,linkcolor=blue,urlcolor=blue,
 pdftitle={Sharp Compatibility Thresholds for High-Derivative Sampling Polynomials},
 pdfauthor={Seokho Jin},pdfsubject={Interlacing and compatibility of polynomials from binomially weighted samples of high derivatives}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathbb D}
\newcommand{\T}{\mathbb T}
\newcommand{\dd}{\,\mathrm dt}
\DeclareMathOperator{\Log}{Log}
\DeclareMathOperator{\csch}{csch}
\DeclareMathOperator{\sech}{sech}
\title[Compatibility thresholds for high derivatives]{Sharp Compatibility Thresholds for High-Derivative Sampling Polynomials}
\author{Seokho Jin}
\thanks{ORCID: 0000-0002-9808-4630.}
\address{Department of Mathematics, Chung-Ang University, 84 Heukseok-ro, Dongjak-gu, Seoul 06974, Republic of Korea}
\address{School of Mathematics, Korea Institute for Advanced Study, 85 Hoegiro, Dongdaemun-gu, Seoul 02455, Republic of Korea}
\email{archimed@cau.ac.kr}
\date{30 November 2026}
\begin{document}
\begin{abstract}
For a class of even entire functions represented by positive kernels with
double-exponential decay, let $P_n$ be the binomially weighted sampling
polynomial of the $n$th derivative on a common sampling progression.
We obtain asymptotically sharp bounds on positive odd $\ell$ and positive
even $L$ for which every nonzero real combination of $P_m,iP_{m+\ell}$
and every nonzero nonnegative combination of $P_m,P_{m+2},\ldots,P_{m+L}$,
respectively, have only simple unit-circle zeros. The upper bounds come
from two-term combinations with off-circle zeros, although each summand
has only simple unit-circle zeros. For full derivative period polynomials
of normalized level-one Hecke eigenforms of weight $k$, the least positive odd $\ell$ and
positive even $L$ admitting off-circle zeros, with derivative order zero
as the base, are asymptotic to $\frac13k\log k$ and $k\log k$, respectively, uniformly
in the eigenform.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Even when every polynomial in a family has only simple zeros on the
unit circle, a linear combination can have zeros elsewhere. Unlike previous work on the zeros of higher derivatives themselves
\cite{FarmerRhoades,KiRepeated,GunnsHughes2019}, we study combinations of
binomially weighted sampling polynomials formed from derivatives of
different orders. We ask how far apart the derivative orders can be while
all combinations of a prescribed type retain simple unit-circle zeros.

Let $F$ be an entire function.  For a spacing $\delta>0$ and integers
$d\ge1$, $n\ge0$, define
\begin{equation}\label{eq:sampling}
 P_{d,n,\delta}[F](z)
 :=\sum_{j=0}^{d}\binom dj
 F^{(n)}\!\left(\delta\left(j-\frac d2\right)\right)z^j.
\end{equation}
This polynomial is formed from the values of $F^{(n)}$ on a centered
arithmetic progression. The binomial weights allow the polynomial to be expressed as a single
integral in Section~\ref{sec:finite}.1.

Assume that $F$ is even and real on the real axis and that the sampling
polynomials under consideration have degree $d$.
For a polynomial $p$ of degree at most $d$, let
\[
 p^*(z):=z^d\overline{p(1/\bar z)}
\]
be its conjugate-reciprocal polynomial with respect to degree $d$.  Evenness gives
\[
 P_{d,n,\delta}[F]^*=(-1)^nP_{d,n,\delta}[F].
\]
Thus $P_{d,n,\delta}[F]$ is self-inversive with factor $(-1)^n$.
Fix an integer $m\ge0$ and a positive odd integer $\ell$.
Then $P_{d,m,\delta}[F]$ and $iP_{d,m+\ell,\delta}[F]$ have the same
self-inversive factor. We consider the real pencil
\begin{equation}\label{eq:physical-pencil}
 P_{d,m,\delta}[F]+iU P_{d,m+\ell,\delta}[F],
 \qquad U\in\R\cup\{\infty\},
\end{equation}
where $U=\infty$ denotes $iP_{d,m+\ell,\delta}[F]$.\enlargethispage{2pt}

For derivative orders of the same parity, we consider the nonzero sums
\[
 \sum_{j=0}^{N}a_jP_{d,m+2j,\delta}[F],\qquad a_j\ge0,
\]
where $N\ge0$ and the coefficients are not all zero.

We ask when every polynomial in the pencil~\eqref{eq:physical-pencil}, or
every nonzero nonnegative sum above, has exactly $d$ simple zeros on the
unit circle. For real polynomials, strong compatibility requires every
nonzero real linear combination to have only real zeros, whereas
compatibility requires this only for nonzero combinations with nonnegative
coefficients
\cite{Obreschkoff1963,Dedieu1992,DedieuGregorac1994,ChudnovskySeymour2007}.
We study the corresponding conditions on the unit circle, with the
additional requirement that all zeros be simple.

By Obreschkoff's theorem, applied after the Cayley transformation of
Section~\ref{sec:finite}.2 (see Lemma~\ref{lem:projective-obreschkoff}), if
$P_{d,m,\delta}[F]$ and $P_{d,m+\ell,\delta}[F]$ have $d$ simple zeros
on the unit circle, every member of the pencil~\eqref{eq:physical-pencil}
has $d$ simple zeros on the unit circle if and only if their zeros
alternate strictly around the circle.

Theorems~\ref{thm:capacity}--\ref{thm:filter-bandwidth} give asymptotically
sharp bounds on $\ell$ for the real pencils and on $2N$ for the nonnegative
sums. These bounds are governed by two kernel-independent thresholds in
the comparison parameter defined in Section~1.2. The finite bounds are
sharp even when failure requires a zero off the unit circle: two-term
combinations suffice, although both polynomials separately have only
simple unit-circle zeros. Theorem~\ref{thm:arithmetic-cone} establishes
corresponding results for full derivative period polynomials of level-one
Hecke eigenforms.

Two examples satisfying the kernel assumptions below are the shifted
Riemann $\xi$-function $8\xi(1/2+z)$ and the modified Bessel functions
$16K_{z/2}(2\gamma)$, $\gamma>0$; see Sections~\ref{sec:fixed}.3
and~\ref{sec:fixed}.4. We consider even entire
functions of the following form:
\[
 F(z)=32\int_0^\infty \mathcal K(t)\cosh(zt)\,\mathrm dt,
 \qquad
 \mathcal K(t)=c_0e^{\alpha t-\gamma e^{2t}}h(t),
 \qquad c_0,\gamma>0,\quad\alpha\ge0.
\]
The factor $32$ is a normalization. The function $h$ is real and bounded
above and below by positive constants on $(0,\infty)$, is holomorphic on
$\{\Re t>0,\ |\Im t|<\pi/4\}$, and for every $0<\eta<\pi/4$ satisfies
\[
 h(t)=1+O_\eta(e^{-2\Re t})
 \quad (\Re t\to\infty,\ |\Im t|\le\pi/4-\eta).
\]
The positivity of $\mathcal K$ ensures that
$F^{(n)}(d\delta/2)>0$, so each sampling polynomial has degree $d$.

\subsection{A special case: fixed sampling spacing}
\enlargethispage{1\baselineskip}
Fix a sampling spacing $\delta>0$ and a sequence of positive integers
$(d_m)_{m\ge1}$ satisfying
\[
 \frac{d_m}{m}\longrightarrow\beta\in(0,\infty).
\]
For each $m$, write
\[
 P_n:=P_{d_m,n,\delta}[F],\qquad n\ge m.
\]
\begin{enumerate}
\renewcommand{\labelenumi}{(\roman{enumi})}
\item Let $\ell_m^{\rm fail}$ be the smallest positive odd integer $\ell$
for which there exists $U\in\R\cup\{\infty\}$ such that
\[
 P_m+iUP_{m+\ell}
\]
does not have exactly $d_m$ simple zeros on the unit circle.
\item Let $L_m^+$ be the smallest positive even integer $L$ for which
there exist nonnegative coefficients $a_0,\ldots,a_{L/2}$, not all zero,
such that
\[
 \sum_{j=0}^{L/2}a_jP_{m+2j}
\]
does not have exactly $d_m$ simple zeros on the unit circle.
\end{enumerate}
If no such integer exists, the corresponding quantity is set equal to $\infty$.

\begin{theorem}[Fixed-spacing trichotomy]\label{thm:main}
Under the preceding assumptions, there exists $m_0$ such that, for every
$m\ge m_0$ and every integer $n\ge m$, the polynomial
$P_{d_m,n,\delta}[F]$ has exactly $d_m$ simple zeros on the unit circle.
The quantities $\ell_m^{\rm fail}$ and $L_m^+$ satisfy the following trichotomy.
All asymptotic relations below are as $m\to\infty$, and each equality to
$\infty$ holds for all sufficiently large $m$.
\begin{enumerate}
\item If $0<\delta<2$, then
\[
 \ell_m^{\rm fail}\sim
 \frac{\pi}{4}\left(\frac{\beta\delta}{4\gamma}\right)^{\delta/2}
 m^{\delta/2}\log m,
 \qquad
 L_m^+\sim
 \frac{\pi}{2}\left(\frac{\beta\delta}{4\gamma}\right)^{\delta/2}
 m^{\delta/2}\log m.
\]
\item If $\delta=2$, then
\[
 \ell_m^{\rm fail}=
 \begin{cases}
  \infty, & 0<\gamma\le\pi/4,\\[2mm]
  \displaystyle
  \frac{\pi\beta}{2(4\gamma-\pi)}m\log m\,(1+o(1)), & \gamma>\pi/4,
 \end{cases}
\]
and
\[
 L_m^+=
 \begin{cases}
  \infty, & 0<\gamma\le\pi/2,\\[2mm]
  \displaystyle
  \frac{\pi\beta}{2(2\gamma-\pi)}m\log m\,(1+o(1)), & \gamma>\pi/2.
 \end{cases}
\]

\item If $\delta>2$, then $\ell_m^{\rm fail}=L_m^+=\infty$.
Thus there is no restriction on the separation of derivative orders in
either type of combination.
\end{enumerate}
\smallskip
Whenever a finite asymptotic formula is given above, it remains valid if
the minimum in the corresponding definition is taken only over
combinations having a zero off the unit circle.
\end{theorem}

The distinction between the three spacing regimes comes from the quantity
\[
 x_{m,\infty}=d_me^{-\delta r_m},
\]
where $r_m$ is the unique positive solution of
\[
 2\gamma e^{2r_m}
 =\frac{m}{r_m}+\alpha+\frac{d_m\delta}{2}\coth(\delta r_m).
\]
By~\eqref{eq:fixed-center},
\[
 r_m=\tfrac12\log\frac{d_m\delta}{4\gamma}+o(1),
 \qquad
 x_{m,\infty}\sim\left(\frac{4\gamma}{\delta}\right)^{\delta/2}
 d_m^{1-\delta/2}.
\]
Thus $x_{m,\infty}$ tends to infinity, $2\gamma$, or zero according as
$\delta<2$, $\delta=2$, or $\delta>2$. The two thresholds $\pi/2$ and
$\pi$ therefore yield the critical values $\gamma=\pi/4$ and
$\gamma=\pi/2$ when $\delta=2$.
The limiting value alone does not settle the two equality cases; these
follow from the next-order estimate~\eqref{eq:equality-deficit}.

In the examples of Section~\ref{sec:fixed}, the shifted Riemann
$\xi$-function has $\gamma=\pi$, and the Bessel family realizes every
$\gamma>0$.

\subsection{General sampling spacings}
The main results of this paper, Theorems~\ref{thm:capacity}--\ref{thm:filter-bandwidth},
allow the sampling spacing $\delta_m$ to depend on $m$. The fixed-spacing
trichotomy follows from these results, with a separate argument for the
two equality cases. For $n\ge m$, let
$r_n$ be the positive solution of the preceding saddle-point equation with
$m$ replaced by $n$ and $\delta$ by $\delta_m$, keeping $d_m$ fixed.
Assume that $d_m\asymp m$, that $0<\delta_m\le\delta_{\max}<\infty$, and
that $\delta_m r_m\to\infty$ as $m\to\infty$.

The comparison parameter is
\[
 x_{m,n}:=d_m\frac{e^{-\delta_m r_m}-e^{-\delta_m r_n}}
 {1-e^{-\delta_m(r_m+r_n)}}.
\]
It increases from $0$ towards $x_{m,\infty}=d_me^{-\delta_m r_m}$ as $n$
increases. The parameter is also defined for real $n\ge m$; sampling
polynomials themselves use only integer derivative orders.

For all sufficiently large $m$, every sampling polynomial
$P_{d_m,n,\delta_m}[F]$, $n\ge m$, has $d_m$ simple zeros on the unit circle
(Theorem~\ref{thm:capacity}). The zeros of their combinations are governed
by two thresholds in $x_{m,n}$. Fix $X<\infty$ and
$0<\omega<\pi/2$. The following statements hold for all sufficiently
large $m$.
\begin{enumerate}
\renewcommand{\labelenumi}{(\roman{enumi})}
\item \textit{Opposite-parity pairs.} If $n-m$ is positive and odd and
$x_{m,n}\le\pi/2-\omega$, then every member of the real pencil~\eqref{eq:physical-pencil} has
$d_m$ simple zeros on the unit circle. If $\pi/2+\omega\le x_{m,n}\le X$,
there is a finite real $U$ for which the corresponding pencil member has
a zero off the unit circle.
\item \textit{Same-parity families.} For derivative orders
$n_1,\ldots,n_N\ge m$ of the same parity with $x_{m,n_j}\in[0,X]$, if
\[
 \max_j x_{m,n_j}-\min_j x_{m,n_j}\le\pi-\omega,
\]
then every nonzero nonnegative combination of their sampling polynomials
has $d_m$ simple zeros on the unit circle. The lower bound on $m$ for
this conclusion is independent of the selected orders, the number of terms,
and their coefficients. If $n-m$ is positive and even and
$\pi+\omega\le x_{m,n}\le X$, some positive combination of the polynomials of orders $m$ and $n$ has
at least four zeros off the unit circle.
\end{enumerate}
Proposition~\ref{prop:phase} and Theorems~\ref{thm:capacity}--\ref{thm:filter-bandwidth}
give the precise bounds, including shrinking error margins and the
asymptotic formulas for $\ell_m^{\rm fail}$ and $L_m^+$.

The key estimate in the proof is a uniform comparison of auxiliary
polynomials associated with different derivative orders.

Put $\rho_m=e^{-\delta_m r_m}$ and
\[
 B_{r_m}(t,v)=(1-\rho_m v)e^{\delta_m t/2}
             +(v-\rho_m)e^{-\delta_m t/2}.
\]
Define the auxiliary polynomial
\[
 J_n^{[r_m]}(v)=
 \frac{\displaystyle\int_0^\infty
 t^n\mathcal K(t)B_{r_m}(t,v)^{d_m}\,\mathrm dt}
 {\displaystyle\int_0^\infty
 t^n\mathcal K(t)B_{r_m}(t,0)^{d_m}\,\mathrm dt}.
\]
Write $I_n^{[r_m]}$ for the positive denominator and set
$b_{\rho_m}(v)=(v-\rho_m)/(1-\rho_m v)$. For integer $n$, identity
\eqref{eq:pullback} states that
\[
 \begin{aligned}
 &(1-\rho_m v)^{d_m}P_{d_m,n,\delta_m}[F](b_{\rho_m}(v))\\
 &\quad=16I_n^{[r_m]}\bigl((J_n^{[r_m]})^*(v)+(-1)^nJ_n^{[r_m]}(v)\bigr),
 \end{aligned}
\]
where reversal is taken with respect to degree $d_m$.
Since $b_{\rho_m}$ preserves the unit circle, the identity reduces the
zero problem for the sampling polynomials to that for the displayed
combinations of $J_n^{[r_m]}$ and their reversals. The positive factors
$I_n^{[r_m]}$ preserve the signs of coefficients in nonnegative sums.

For all sufficiently large $m$, the polynomials $J_n^{[r_m]}$ are
zero-free on a fixed disk of radius $R_1>1$, uniformly in $n\ge m$.
Theorem~\ref{thm:response} gives, for each fixed $X<\infty$,
\[
 \frac{J_n^{[r_m]}(v)}{J_m^{[r_m]}(v)}
 =e^{-x_{m,n}v}+O_X(\varepsilon_m),
 \qquad |v|\le R_1,\quad 0\le x_{m,n}\le X,
\]
where
\[
 \varepsilon_m=e^{-\delta_m r_m}+(2\gamma e^{2r_m})^{-1/2}.
\]

\subsection{An arithmetic consequence for derivative period polynomials}\label{sec:intro-arithmetic}
Let $S_k(\mathrm{SL}_2(\mathbb Z))$ denote the space of level-one cusp
forms of weight $k$, and let $k$ be even.  A normalized level-one Hecke
eigenform $f\in S_k(\mathrm{SL}_2(\mathbb Z))$ has Fourier expansion
\[
 f(z)=\sum_{r\ge1}a_f(r)e^{2\pi irz},\qquad a_f(1)=1.
\]
For $\Re s$ large, write
\[
 L_f(s):=\sum_{r\ge1}a_f(r)r^{-s},
 \qquad \Lambda_f(s):=(2\pi)^{-s}\Gamma(s)L_f(s).
\]
The completed function $\Lambda_f$ extends to an entire function.
For an integer $\mu\ge0$, define the derivative period polynomial
\cite[Conjecture~1.3]{DiamantisRolen2018} by
\begin{equation}\label{eq:arithmetic-Q}
 Q_{f,\mu}(z):=\sum_{j=0}^{k-2}\binom{k-2}{j}i^{1-j}
 \Lambda_f^{(\mu)}(j+1)z^{k-2-j}.
\end{equation}
We use the full polynomial, rather than its odd or even part.
For $\mu=0$ this is the usual period polynomial; for higher $\mu$ it uses
derivatives of $\Lambda_f$ at the same integers $1,\ldots,k-1$.

Craig and Raji proved that, at derivative order zero, the period polynomials
of nonzero nonnegative linear combinations of normalized level-one Hecke
eigenforms of sufficiently large common weight have all their zeros on the
unit circle~\cite{CraigRaji2025}. Individual unit-circle zeros and adjacent-order
interlacing for derivative period polynomials were established in
\cite{JinSharpSampling2026}. The scale $k\log k$ also appears in the study of the odd parts of
derivative period polynomials~\cite{JinOddPeriod2026}. The problem here is
to determine when combinations of the full polynomials, allowing both
the eigenforms and the derivative orders to vary, preserve simple
unit-circle zeros.

For $k-1>2\pi$ and real $\mu\ge0$, let
$\phi_{k,\mu}\in[0,2\pi)$ be the unique number satisfying
\begin{equation}\label{eq:arithmetic-saddle}
 \mu=(k-1)\frac{\phi_{k,\mu}}{2\pi-\phi_{k,\mu}}
 \log\frac{k-1}{2\pi-\phi_{k,\mu}}.
\end{equation}
This defines a strictly increasing function $\mu\mapsto\phi_{k,\mu}$ from
$[0,\infty)$ onto $[0,2\pi)$.

\begin{theorem}[Nonnegative linear combinations and real pencils of derivative period polynomials]\label{thm:arithmetic-cone}
Fix $\omega>0$.  There is $k_0(\omega)$ such that the following statements
hold for every even $k\ge k_0(\omega)$ for which
$S_k(\mathrm{SL}_2(\mathbb Z))\ne\{0\}$. All eigenforms below have weight
$k$, and all derivative orders are nonnegative integers.

\begin{enumerate}
\item Let $f_1,\ldots,f_N$ be normalized level-one Hecke eigenforms, and let
$\mu_1,\ldots,\mu_N$ have the same parity.  If
\[
 \operatorname{diam}\{\phi_{k,\mu_1},\ldots,\phi_{k,\mu_N}\}
 \le\pi-\omega,
\]
then every nonzero combination
\[
 \sum_{j=1}^N b_jQ_{f_j,\mu_j}(z),\qquad b_j\ge0,
\]
has exactly $k-2$ simple zeros on the unit circle.

\item If $f,g$ are normalized level-one Hecke eigenforms and $\mu<\nu$ have the same parity
with
\[
 \phi_{k,\nu}-\phi_{k,\mu}\ge\pi+\omega,
\]
then some $c>0$ makes $Q_{f,\mu}+cQ_{g,\nu}$ have at least four zeros away
from the unit circle.  Both $Q_{f,\mu}$ and $Q_{g,\nu}$ have only simple zeros on
the unit circle.

\item If $f,g$ are normalized level-one Hecke eigenforms and $\mu<\nu$ have opposite parity
with
\[
 \phi_{k,\nu}-\phi_{k,\mu}\le\frac\pi2-\omega,
\]
then every member of the real pencil
\[
 Q_{f,\mu}+iUQ_{g,\nu},\qquad U\in\mathbb R\cup\{\infty\},
\]
has exactly $k-2$ simple zeros on the unit circle.
Here $U=\infty$ denotes $iQ_{g,\nu}$. The zeros of $Q_{f,\mu}$ and
$Q_{g,\nu}$ alternate strictly around the unit circle.  If instead
$\phi_{k,\nu}-\phi_{k,\mu}\ge\pi/2+\omega$, then one finite real $U$ produces a
zero away from the unit circle.
\end{enumerate}

For a normalized level-one Hecke eigenform $f$, let $L_{f,k}^+$ be the
smallest positive even integer $L$ for which there exist nonnegative
coefficients $b_\nu$, not all zero, such that
\[
 \sum_{\substack{0\le\nu\le L\\2\mid\nu}}b_\nu Q_{f,\nu}
\]
has a zero off the unit circle. Let $\ell_{f,k}^{\mathrm{fail}}$ be the
smallest positive odd integer $\nu$ for which there exists $U\in\R$ such
that
\[
 Q_{f,0}+iUQ_{f,\nu}
\]
has a zero off the unit circle. Set either quantity equal to $\infty$ if
no such integer exists.
Then, as $k\to\infty$ through such weights, uniformly in $f$,
\begin{equation}\label{eq:arithmetic-first-failure}
 L_{f,k}^+\sim (k-1)\log\frac{k-1}{\pi},
 \qquad
 \ell_{f,k}^{\mathrm{fail}}\sim
 \frac{k-1}{3}\log\frac{2(k-1)}{3\pi}.
\end{equation}
\end{theorem}

Let $g=\sum_j b_jf_j$, where the $f_j$ are normalized level-one Hecke
eigenforms of weight $k$, and the $b_j$ are nonnegative and not all zero.
Define $L_g$ and $\Lambda_g$ by linearity and $Q_{g,\mu}$ by
\eqref{eq:arithmetic-Q}. Thus
\[
 Q_{g,\mu}=\sum_j b_jQ_{f_j,\mu}.
\]
By Theorem~\ref{thm:arithmetic-cone}(1), $Q_{g,\mu}$ has exactly $k-2$
simple zeros on the unit circle for all sufficiently large even $k$,
uniformly in $g$ and all integers $\mu\ge0$.
This recovers the result of Craig and Raji~\cite{CraigRaji2025} at order
zero. The conclusion for a common derivative order also follows from
\cite[Theorems~1.1--1.2]{JinSharpSampling2026}; see
Remark~\ref{rem:arithmetic-scope}. The new assertions in
Theorem~\ref{thm:arithmetic-cone} concern combinations of distinct
derivative orders.

For even derivative orders, Corollary~\ref{cor:arithmetic-concrete} gives an
explicit $k\log k$ range in which every nonzero nonnegative combination has
simple unit-circle zeros, and a two-term counterexample above that range.

The bound in Theorem~\ref{thm:arithmetic-cone}(1) depends on the spread
of the values of $\phi_{k,\mu}$, not just on the largest derivative order.
Since $\phi_{k,\mu}\to2\pi$ as $\mu\to\infty$, Corollary~\ref{cor:arithmetic-tail}
gives compatibility, for all sufficiently large $k$, for finite families
of one parity whose derivative orders are all sufficiently large.

Theorem~\ref{thm:arithmetic-cone} assumes a fixed $\omega>0$; it does not
treat $\omega=\omega_k\to0$ or exact finite-$k$ endpoints.

The fixed-kernel hypotheses do not apply directly to derivative period
polynomials: the integral kernel varies with the weight and the eigenform,
and its positivity is not assumed. We use the estimate of
\cite[Propositions~3.6--3.7]{JinOddPeriod2026}, stated in
Lemma~\ref{lem:arithmetic-edge}, in place of
Theorem~\ref{thm:response}. The polynomial lemmas of
Sections~\ref{sec:finite} and~\ref{sec:thresholds} still apply.

Put $d=k-2$.
For all sufficiently large $k$, Lemma~\ref{lem:arithmetic-edge} gives
$\Lambda_f^{(\mu)}(k-1)>0$. Define
\[
 J_{f,\mu}(w)=\sum_{r=0}^{d/2-1}\binom dr
 \frac{\Lambda_f^{(\mu)}(k-1-r)}{\Lambda_f^{(\mu)}(k-1)}w^r
 +\frac12\binom d{d/2}
 \frac{\Lambda_f^{(\mu)}(k/2)}{\Lambda_f^{(\mu)}(k-1)}w^{d/2}.
\]
Then $J_{f,\mu}(0)=1$. The functional equation
$\Lambda_f(s)=(-1)^{k/2}\Lambda_f(k-s)$ gives, by
\eqref{eq:arithmetic-completion},
\[
 Q_{f,\mu}(z)=i^{1-d}\Lambda_f^{(\mu)}(k-1)
 \bigl(J_{f,\mu}(iz)+(-1)^{k/2+\mu}J_{f,\mu}^*(iz)\bigr).
\]
Here reversal is taken with respect to degree $d$. The factor $1/2$ in
$J_{f,\mu}$ ensures that the central coefficient is not counted twice.

For each fixed $R>1$, Lemma~\ref{lem:arithmetic-edge} gives zero-freeness
of these auxiliary polynomials on $|w|\le R$ and the estimate
\[
 \frac{J_{g,\nu}(w)}{J_{f,\mu}(w)}
 =e^{-(\phi_{k,\nu}-\phi_{k,\mu})w}+O_R(k^{-1}),
 \qquad |w|\le R,
\]
uniformly in the normalized level-one Hecke eigenforms $f,g$ of weight $k$
and the integer orders $\mu,\nu$. Thus the difference
$\phi_{k,\nu}-\phi_{k,\mu}$ plays the same role as $x_{m,n}$ in the
fixed-kernel setting. The polynomial $Q_{f,\mu}$ is used only for integer
$\mu$; only~\eqref{eq:arithmetic-saddle} is interpolated to real $\mu$
when determining the first-failure orders.

\subsection{Relation to earlier work and proof strategy}
Jensen polynomials associated with an entire function use its Taylor
coefficients at one point
\cite{GriffinOnoRolenZagier2019,GriffinEtAlXi,Holland2026}.
In \eqref{eq:sampling}, the coefficients instead use values of a fixed
derivative $F^{(n)}$ at the points of an arithmetic progression.
In the finite-difference setting of
\cite[Theorem~2]{BrandenKrasikovShapiro2016}, the mesh is the minimum
distance between consecutive zeros of the polynomial to which the
operator is applied. Here $\delta$ is the spacing between sampling points.  Interlacing
under variation of modular weight or level was studied in
\cite{BrelandEtAl2025}; here the weight is fixed and the derivative order
varies.  Unlike \cite{JinJacobiEndpoint2026}, which varies the odd sampling degree
with the function and spacing fixed, each comparison here varies the
derivative order with the sampling degree and spacing fixed.  Appendix~\ref{app:comparisons}
records the exact identity that distinguishes the latter comparison from the
present one.

Sections~\ref{sec:finite} and~\ref{sec:analytic} establish the polynomial
criteria and the uniform exponential comparison, respectively.
Sections~\ref{sec:thresholds} and~\ref{sec:capacity} use these results
to prove Theorems~\ref{thm:capacity}--\ref{thm:filter-bandwidth}.
Section~\ref{sec:fixed} treats fixed sampling spacings and examples,
and Section~\ref{sec:arithmetic-application} proves
Theorem~\ref{thm:arithmetic-cone}.
The appendices contain the uniform saddle-point estimates and comparisons
with related preservation problems.

\section{General threshold theorems}\label{sec:results}

In this section the kernel is fixed, but the spacing $\delta_m$ may
depend on the base order $m$. The proofs are given in
Sections~\ref{sec:thresholds} and~\ref{sec:capacity}.

Throughout the paper, we regard the zero polynomial as real-rooted in
compatibility and preservation statements. When counting zeros or
requiring simplicity, we exclude the zero polynomial.

The two kernels in Section~\ref{sec:fixed} have the form
$c_0e^{\alpha t-\gamma e^{2t}}h(t)$. We use the following sufficient
conditions on the kernel.

\begin{definition}[Kernel assumptions]\label{def:kernel}
Fix $c_0,\gamma>0$ and $\alpha\ge0$.  Let the kernel $\mathcal K$ have the form
\begin{equation}\label{eq:kernel}
 \mathcal K(t)=c_0 e^{\alpha t-\gamma e^{2t}}h(t),\qquad t>0,
\end{equation}
where $h$ is holomorphic on $\{\Re t>0,\ |\Im t|<\pi/4\}$, is real and
bounded above and below by positive constants on $(0,\infty)$, and for
every fixed $H<\infty$ and $0<\eta<\pi/4$ satisfies
\begin{equation}\label{eq:amplitude}
 h(u+y)=1+O_{H,\eta}(e^{-2u})
 \quad (|\Re y|\le H,\ |\Im y|\le\pi/4-\eta),\qquad u\to\infty.
\end{equation}
Set
\[
 F(z):=32\int_0^\infty \mathcal K(t)\cosh(zt)\dd,
 \qquad \Omega(t):=2\gamma e^{2t}.
\]
We use the same normalization as in the Introduction.
\end{definition}
For fixed $R<\infty$ and $q\in\mathbb Z_{\ge0}$, the integrands obtained
after $q$ derivatives in $z$, uniformly for $|z|\le R$, are bounded by
a constant times
\[
 (1+t)^q\exp\left(-\frac{\gamma}{2}e^{2t}+(\alpha+R)t\right).
\]
This majorant is integrable on $(0,\infty)$, so differentiation under
the integral is valid, and $F$ is even and entire with real Taylor coefficients. Moreover,
\[
 F^{(n)}(a)>0\qquad(a>0,\ n\in\mathbb Z_{\ge0}).
\]
The holomorphy of $h$ is used in the contour deformation, and
\eqref{eq:amplitude} controls its contribution near the saddle.
The implicit constants may depend on the fixed kernel.

Differentiation contributes the factor $t^n$.  For $n>0$, $d\ge2$, and
$\delta>0$, define the \emph{saddle point}
$r_n:=r_{n,d,\delta}$ as the unique positive solution of
\begin{equation}\label{eq:center}
 \Omega(r_n)
 =\frac{n}{r_n}+\alpha+\frac{d\delta}{2}\coth(\delta r_n).
\end{equation}
Equation~\eqref{eq:center} is the stationarity condition for the leading
logarithmic phase defined in~\eqref{eq:real-phase}.  Existence and uniqueness
follow because the right-hand side minus the left-hand side is strictly
decreasing from $+\infty$ to $-\infty$.  When $n$ varies, $d$ and
$\delta$ are held fixed. We also allow real $n>0$ in~\eqref{eq:center}
when inverting the map $n\mapsto r_n$. The integrals in
Section~\ref{sec:finite} use the real power $t^n$ for $t>0$; the sampling
polynomial $P_{d,n,\delta}[F]$ is used only at integer derivative orders.

For positive integers $m$, let $d_m\in\mathbb Z_{\ge2}$ and
$\delta_m>0$, and set $r_m:=r_{m,d_m,\delta_m}$.  Assume
\begin{equation}\label{eq:regime}
 \begin{gathered}
 m\to\infty,\qquad
 0<\beta_-\le d_m/m\le\beta_+<\infty,\\
 0<\delta_m\le\delta_{\max}<\infty,\qquad
 \delta_mr_m\to\infty.
 \end{gathered}
\end{equation}
The cases $d_m/m\to0$ and $d_m/m\to\infty$ are not covered. If
$d_m/m\to0$, the term $m/r_m$ in~\eqref{eq:center} need not be
negligible relative to $(d_m\delta_m/2)\coth(\delta_mr_m)$. If
$d_m/m\to\infty$, the bound $d_m=O(m)$ used in the estimates for a
single derivative order is no longer available.
\enlargethispage{1\baselineskip}

Put
\begin{equation}\label{eq:base-parameters}
 \rho_m:=e^{-\delta_mr_m},\qquad x_{m,\infty}:=d_m\rho_m,\qquad
 \varepsilon_m:=\rho_m+\Omega(r_m)^{-1/2}.
\end{equation}
For comparison parameters in a fixed bounded range,
Theorem~\ref{thm:response} bounds the comparison error by a constant
times $\varepsilon_m$. We use $\eta_m>0$ for a margin from the
relevant threshold. The condition $\eta_m/\varepsilon_m\to\infty$
makes this margin asymptotically larger than the comparison error.

\subsection{The parameter \texorpdfstring{$x_{m,n}$}{x(m,n)}}
For a later real order $n\ge m$, let
$r_n:=r_{n,d_m,\delta_m}$ and $\rho_n:=e^{-\delta_mr_n}$.  Since
$0<\rho_n\le\rho_m<1$, define
\begin{equation}\label{eq:relative-parameter}
 x_{m,n}:=d_m\frac{\rho_m-\rho_n}{1-\rho_m\rho_n},
\end{equation}
where the fraction is the pseudohyperbolic distance between the two disk
points $\rho_m$ and $\rho_n$.
By~\eqref{eq:order-map}--\eqref{eq:order-derivative}, $r_n$ is continuous and
strictly increasing in $n\ge m$ and tends to infinity. Hence $x_{m,n}$
is continuous and strictly increasing and has range $[0,x_{m,\infty})$.  For integer derivative orders the attained
set is a discrete subset of this interval.  In particular,
\[
 x_{m,\infty}=\sup_{n\ge m}x_{m,n},
\]
and the supremum is not attained at a finite order. Whenever
$x_{m,\infty}$ converges as $m\to\infty$, its limit is denoted by
$x_\infty$. Section~\ref{sec:capacity} obtains the asymptotic formulas for the first
failing orders by inverting the map $n\mapsto x_{m,n}$.

Throughout, $\D:=\{v\in\mathbb C:|v|<1\}$ and $\T:=\partial\D$.
We say that two degree-$d_m$ polynomials with simple zeros on $\T$
\emph{strictly interlace} on the unit circle if every open arc between consecutive zeros of
either polynomial contains exactly one zero of the other.  A real binary form
of degree $d$ is a homogeneous real polynomial in two variables of degree
$d$.  We say that two nonzero real binary forms \emph{weakly interlace} if all of
their projective zeros are real and, counted with multiplicity, can be ordered
alternately, with equality allowed.  The point at infinity is included in this
projective ordering.
Homogenization records an affine degree drop as a zero at infinity, so every
pencil member retains the same projective degree.

The results below place the opposite-parity transition at
$x_{m,n}=\pi/2$, up to the stated error margins. For same-parity
families, they give the corresponding diameter bound $\pi$, with
sharpness already for a pair consisting of the base order and one
later order.

Define
\begin{equation}\label{eq:firstfail}
 \ell_m^{\rm fail}
 :=\min\left\{\ell\in2\mathbb Z_{\ge0}+1:
 \begin{array}{l}
 \text{there exists }U\in\R\cup\{\infty\}\text{ such that}\\
 P_{d_m,m,\delta_m}[F]+iU P_{d_m,m+\ell,\delta_m}[F]
 \text{ does not have}\\
 \text{exactly }d_m\text{ simple zeros on }\T
 \end{array}\right\},
 \qquad \min\varnothing=\infty.
\end{equation}
A multiple zero on $\T$ already counts as failure, even if no zero has yet
left the circle. The two generators are linearly independent over
$\mathbb R$: the first is a nonzero real polynomial, and the second is
$i$ times a nonzero real polynomial. This independence is preserved by
the common Cayley transformation. Once the two generating polynomials
have simple zeros on $\T$, Lemma~\ref{lem:projective-obreschkoff} shows
that the condition in \eqref{eq:firstfail} is equivalent to failure of
strict interlacing on $\T$.  The quantitative statements below apply outside the specified error
margins. They do not give a general exact formula for the least failing
order at finite $m$.

\begin{theorem}[Opposite-parity threshold theorem]\label{thm:capacity}
Assume the kernel hypotheses of Definition~\ref{def:kernel} and the regime
\eqref{eq:regime}.  There exists
$m_0$ such that, for every $m\ge m_0$ and every integer $n\ge m$,
the polynomial $P_{d_m,n,\delta_m}[F]$ has $d_m$ simple zeros on $\T$.
Moreover:
\begin{enumerate}
\item If $x_{m,\infty}\to\infty$, then
\begin{equation}\label{eq:infinite-capacity}
 \ell_m^{\rm fail}\sim\frac\pi2 r_m e^{\delta_mr_m}.
\end{equation}
\item If $x_{m,\infty}\to x_\infty\in(\pi/2,\infty)$, then
\begin{equation}\label{eq:finite-capacity}
 \ell_m^{\rm fail}\sim\frac{\pi}{2x_\infty-\pi}d_mr_m.
\end{equation}
\item Let $x_{m,\infty}$ be bounded and let $0<\eta_m<\pi/2$ satisfy
$\eta_m/\varepsilon_m\to\infty$.  If
$x_{m,\infty}\le\pi/2-\eta_m$, then $\ell_m^{\rm fail}=\infty$ for all sufficiently
large $m$.  If $x_{m,\infty}\ge\pi/2+\eta_m$, then for all sufficiently large $m$
there are a positive odd gap $\ell$ and a finite real $U$ for which
\eqref{eq:physical-pencil} has a zero away from $\T$.
\end{enumerate}
More strongly, the scales in~\eqref{eq:infinite-capacity} and
\eqref{eq:finite-capacity} remain sharp even if failure is required to mean
that a zero actually leaves the unit circle.  Fix $\theta>0$.  For all
sufficiently large $m$, case~(1) admits an odd gap
\[
 \ell\le(1+\theta)\frac{\pi}{2}r_me^{\delta_mr_m},
\]
and case~(2) admits an odd gap
\[
 \ell\le(1+\theta)\frac{\pi}{2x_\infty-\pi}d_mr_m.
\]
In each case there is a finite real $U$ for which the corresponding member of
\eqref{eq:physical-pencil} has a zero off $\T$.  Thus failure at the
predicted scale is not merely a multiple zero on $\T$.  The two generating
polynomials themselves still have only simple zeros on $\T$.
If $x_{m,\infty}$ is bounded and
\[
 \frac{|x_{m,\infty}-\pi/2|}{\varepsilon_m}\longrightarrow\infty,
\]
one may choose $\eta_m$ so that
$\eta_m/\varepsilon_m\to\infty$ and
$\eta_m<|x_{m,\infty}-\pi/2|$.  Part~(3) then applies on the corresponding side of $\pi/2$.  The theorem
does not determine the case
$|x_{m,\infty}-\pi/2|=O(\varepsilon_m)$.
\end{theorem}

The constant $\pi/2$ is independent of the kernel. The lower bounds on
$m$ may depend on the fixed kernel and the chosen parameter sequences;
uniformity over unspecified rates of approach is not asserted.

For a nonzero polynomial with nonnegative coefficients, write
\begin{equation}\label{eq:positive-filter-intro}
 A(w):=\sum_{j=0}^{N}a_jw^j\in\R_{\ge0}[w]\setminus\{0\},\qquad
 P_{m,A}(z):=\sum_{j=0}^{N}a_jP_{d_m,m+2j,\delta_m}[F](z).
\end{equation}
Define $L_m^+$ to be the smallest positive even integer $L$ for which some
nonzero nonnegative combination involving only the orders
$m,m+2,\ldots,m+L$ fails to have $d_m$ simple zeros on $\T$; set
$L_m^+:=\infty$ if no such combination exists. Here $L$ bounds $n-m$ for
every selected derivative order $n$; the combination need not use every
intermediate derivative order.  The allowed sets are nested in $L$.  No
monotonicity is asserted for whether a prescribed sequence of combinations
continues to have exactly $d_m$ simple zeros on $\T$ as its maximal derivative
order increases.

\begin{theorem}[Compatibility of same-parity families]\label{thm:filter-cone}
Assume the kernel hypotheses of Definition~\ref{def:kernel} and the regime
\eqref{eq:regime}, and let
$0<\eta_m<\pi$ satisfy $\eta_m/\varepsilon_m\to\infty$.  In parts~(1)
and~(3), fix $X<\infty$.
\begin{enumerate}
\item There exists $m_0$ such that, for every $m\ge m_0$, every finite
family of integer orders $n_j\ge m$ of the same parity, and every family
of nonnegative coefficients $a_j$, not all zero, satisfying
\[
 \{x_{m,n_j}:a_j>0\}\subset[0,X],
 \qquad
 \operatorname{diam}\{x_{m,n_j}:a_j>0\}\le\pi-\eta_m,
\]
the polynomial
\[
 \sum_j a_jP_{d_m,n_j,\delta_m}[F]
\]
has exactly $d_m$ simple zeros on $\T$. The integer $m_0$ is independent
of the selected orders, the number of terms, and their coefficients.
\item If $x_{m,\infty}\le\pi-\eta_m$, the conclusion in part~(1) holds
for all sufficiently large $m$ without any restriction on the selected
orders other than $n_j\ge m$ and their common parity.
\item If positive even integers $L_m$ satisfy
\[
 \pi+\eta_m\le x_{m,m+L_m}\le X,
\]
then an explicit two-term combination with positive coefficients, using only
the orders $m$ and $m+L_m$, has at least four zeros away from $\T$
eventually, although each
generating polynomial still has only simple unit-circle zeros.
\end{enumerate}
\end{theorem}

\begin{theorem}[Asymptotics of \texorpdfstring{$L_m^+$}{L+}]\label{thm:filter-bandwidth}
Let $F$ be associated with a kernel satisfying Definition~\ref{def:kernel},
and assume the regime \eqref{eq:regime}.
\begin{enumerate}
\item If $x_{m,\infty}\to\infty$, then
\begin{equation}\label{eq:filter-bandwidth}
 L_m^+\sim\pi r_me^{\delta_mr_m}.
\end{equation}
\item If $x_{m,\infty}\to x_\infty\in(\pi,\infty)$, then
\[
 L_m^+\sim\frac{\pi}{x_\infty-\pi}d_mr_m.
\]
\item Let $0<\eta_m<\pi$ satisfy
$\eta_m/\varepsilon_m\to\infty$.  If $x_{m,\infty}\le\pi-\eta_m$, then
$L_m^+=\infty$ eventually.  If $x_{m,\infty}$ is bounded and
$x_{m,\infty}\ge\pi+\eta_m$, then $L_m^+<\infty$ eventually.
\end{enumerate}
If $x_{m,\infty}$ is bounded and
\[
 \frac{|x_{m,\infty}-\pi|}{\varepsilon_m}\longrightarrow\infty,
\]
one may choose $\eta_m$ so that
$\eta_m/\varepsilon_m\to\infty$ and
$\eta_m<|x_{m,\infty}-\pi|$.  Part~(3) then applies on the corresponding side of $\pi$.  The theorem does
not determine the case $|x_{m,\infty}-\pi|=O(\varepsilon_m)$.
\end{theorem}

We next record the form of Obreschkoff's theorem used to interpret
$\ell_m^{\rm fail}$.

\begin{lemma}[Obreschkoff criterion for real binary forms]\label{lem:projective-obreschkoff}
Let $P,Q$ be nonzero real binary forms of degree $d$.  Their real projective
zeros weakly interlace if and only if every nonzero real linear combination
$aP+bQ$ has exactly $d$ real projective zeros, counted with multiplicity.  If,
in addition, $P$ and $Q$ are linearly independent and each has simple zeros,
then the following are equivalent:
\begin{enumerate}
\item[(i)] their zeros strictly interlace on the real projective line and they
have no common zero;
\item[(ii)] every nonzero real linear combination $aP+bQ$ has exactly $d$
simple real projective zeros.
\end{enumerate}
\end{lemma}
\begin{proof}
The first assertion is the homogeneous form of the Hermite--Kakeya--Obreschkoff
theorem;
see \cite{Obreschkoff1963}.  For the strict assertion, either (i) or (ii) implies that both $P$ and $Q$
have only simple real projective zeros; in (ii), this follows by taking
the two generators. Choose a point of the real projective line that is
not a zero of $Q$ and use it as the point at infinity. In the resulting
affine coordinate, the zeros of $Q$ are $b_1<\cdots<b_d$.  If $P$ and $Q$ have
no common root, then
\[
 \frac{P(x)}{Q(x)}=a_0+\sum_{j=1}^d\frac{r_j}{x-b_j},
 \qquad r_j:=\frac{P(b_j)}{Q'(b_j)}.
\]
Since $Q'(b_j)$ alternates in sign, strict interlacing makes all residues
$r_j=P(b_j)/Q'(b_j)$ have one common nonzero sign.  Conversely, if the residues have one common nonzero sign, $P/Q$ is strictly
monotone on each interval $(b_j,b_{j+1})$, with opposite infinite limits at
its two endpoints. Thus $P$ has exactly one zero in each of these $d-1$
intervals. Its remaining projective zero, possibly at infinity, lies in the
remaining projective arc between $b_d$ and $b_1$. Hence the zeros of $P$ and
$Q$ strictly interlace.  In that case
\[
 \left(\frac P Q\right)'(x)
 =-\sum_{j=1}^d\frac{r_j}{(x-b_j)^2}\ne0.
\]
The first assertion gives exactly $d$ real projective zeros for every nonzero
pencil member.  The displayed derivative shows that every finite zero of each
level equation $P-tQ=0$ is simple.  At the unique level $t=a_0$ at which the affine degree drops,
the zero at infinity is also simple: in the coordinate $y:=1/x$,
\[
 \frac{P(1/y)}{Q(1/y)}=a_0+y\sum_{j=1}^dr_j+O(y^2),
 \qquad \sum_{j=1}^dr_j\ne0.
\]
Conversely, if linearly independent forms with simple zeros share a root, a
nonzero real linear combination can be chosen whose value and derivative both
vanish there.  If the residues have mixed signs, $(P/Q)'$ vanishes at some point $x_0$
between two adjacent poles.  With $t=P(x_0)/Q(x_0)$, the polynomial
$P-tQ$ has a multiple root at $x_0$.  This proves the strict assertion, including the
possible simple root at the point at infinity.
\end{proof}

\section{From zero-freeness in the disk to unit-circle zeros}\label{sec:finite}

Let $d\ge1$ be an integer, and let $p$ be a polynomial of degree at most
$d$. Let $p^*$ denote its conjugate-reciprocal polynomial with respect
to degree $d$.
If $p$ has no zeros in $\overline\D$,
then $p^*+\sigma p$ has exactly $d$ simple zeros on $\T$ for
$\sigma\in\{1,-1\}$.

Fix the function $F$ defined from a kernel satisfying
Definition~\ref{def:kernel}, integers $d\ge2$ and $m\ge1$, and a spacing
$\delta>0$. For real $n\ge m$, the integrals below use the usual real power $t^n$
for $t>0$; the polynomial $P_{d,n,\delta}[F]$ is used only for integer $n$.

\subsection{The M\"obius change of variables associated with the saddle point}
We derive~\eqref{eq:pullback} from the integral representation of $F$
and the binomial theorem.  For integer $n$, the leading coefficient
$F^{(n)}(d\delta/2)$ is strictly positive by the positivity established
after Definition~\ref{def:kernel}.  Consequently, the leading coefficient of every
member of \eqref{eq:physical-pencil} with finite real $U$ has strictly
positive real part, so every such member has degree $d$.
Every nonzero nonnegative combination also has degree $d$,
since all leading coefficients are positive.

For a reference point $u>0$, put $\rho(u):=e^{-\delta u}$ and define
\begin{equation}\label{eq:B-factor}
 \begin{split}
 B_u(t,v)&:=(1-\rho(u)v)e^{\delta t/2}+(v-\rho(u))e^{-\delta t/2},\\
 C_u(t)&:=e^{\delta t/2}-\rho(u)e^{-\delta t/2}
       =2e^{-\delta u/2}\sinh\frac{\delta(u+t)}2,\\
 q_u(t)&:=\frac{e^{-\delta t}-\rho(u)}{1-\rho(u)e^{-\delta t}}.
 \end{split}
\end{equation}
Then $B_u=C_u(1+vq_u)$, $C_u>0$ on the positive real axis,
$-\rho(u)<q_u(t)<1$, and $q_u(u)=0$. When $u=r_n$, this notation gives
$\rho(u)=\rho_n$. For a real order $n\ge m$, define the positive
normalizing integral and the auxiliary polynomial by
\begin{equation}\label{eq:packet-definition}
 \begin{aligned}
 I_n^{[u]}&:=\int_0^\infty t^n\mathcal K(t)C_u(t)^d\dd>0,\\
 J_n^{[u]}(v)&:=\frac{1}{I_n^{[u]}}
     \int_0^\infty t^n\mathcal K(t)B_u(t,v)^d\dd.
 \end{aligned}
\end{equation}
Since $q_u(t)$ is real for $t>0$, expansion of
$(1+vq_u(t))^d$ shows that $J_n^{[u]}\in\R[v]$, has degree at most $d$, and
satisfies $J_n^{[u]}(0)=1$.  

For $0\le\rho<1$, let
\begin{equation}\label{eq:disk-map}
 b_\rho(v):=\frac{v-\rho}{1-\rho v}.
\end{equation}
Then
\[
 b_\rho'(v)=\frac{1-\rho^2}{(1-\rho v)^2}\ne0,
 \qquad |b_\rho(v)|=1\ (|v|=1),
 \qquad 1-\rho v\ne0\ (|v|\le1).
\]
Thus $b_\rho$ is an automorphism of $\D$ that preserves multiplicity and the
orientation of $\T$.
For integer $n$, the following exact identity relates the auxiliary polynomial to $P_{d,n,\delta}[F]$:
\begin{equation}\label{eq:pullback}
 (1-\rho(u)v)^dP_{d,n,\delta}[F](b_{\rho(u)}(v))
 =16I_n^{[u]}\{(J_n^{[u]})^*(v)+(-1)^nJ_n^{[u]}(v)\}.
\end{equation}
To verify it, write the differentiated $\cosh$ as
$(e^{zt}+(-1)^ne^{-zt})t^n/2$ and sum the binomial expansion.  After
substitution of \eqref{eq:disk-map}, the two linear factors are
$C_u(t)(v+q_u(t))$ and $C_u(t)(1+vq_u(t))$.  Thus
\begin{align*}
&(1-\rho(u)v)^dP_{d,n,\delta}[F](b_{\rho(u)}(v))\\
&\quad=16\int_0^\infty t^n\mathcal K(t)C_u(t)^d
\bigl\{(v+q_u(t))^d+(-1)^n(1+vq_u(t))^d\bigr\}\dd.
\end{align*}
Since $q_u(t)$ is real, the reversal with respect to degree $d$ of
$(1+vq_u(t))^d$ is $(v+q_u(t))^d$; integration gives
\eqref{eq:pullback}. Under $b_{\rho(u)}$, this identity gives a one-to-one
correspondence between the zeros in $\overline\D$ of
$(J_n^{[u]})^*+(-1)^nJ_n^{[u]}$ and those in $\overline\D$ of
$P_{d,n,\delta}[F]$, preserving multiplicities and, on $\T$, cyclic order.

For an odd gap $n-m$, use the base saddle $u=r_m$ for both derivative
orders.  Put
$J_0:=J_m^{[r_m]}$, $J_1:=J_n^{[r_m]}$, and $\sigma:=(-1)^m$.  The corresponding normalized one-parameter family is
\begin{equation}\label{eq:normalized-pencil}
 \Pi_\tau(v):=(J_0^*+\sigma J_0)+i\tau(J_1^*-\sigma J_1),
 \qquad \tau\in\R\cup\{\infty\}.
\end{equation}
Here $\tau=\infty$ denotes the second generator
$i(J_1^*-\sigma J_1)$, up to multiplication by a nonzero scalar.  For finite
$\tau$, the corresponding coefficient in \eqref{eq:physical-pencil} is
\begin{equation}\label{eq:gain}
 U:=\tau\frac{I_m^{[r_m]}}{I_n^{[r_m]}}.
\end{equation}
The positive ratio in~\eqref{eq:gain} may depend on $m$ and $n$, so
a fixed $\tau$ need not correspond to a fixed $U$.

\subsection{A positive-real-part criterion for interlacing}
We prove the assertion at the start of this section by computing the
change in the argument of $p^*/p$ along $\T$. This quotient is a finite
Blaschke product; see~\cite{Simanek2020}. The argument also covers
$\deg p<d$, with $p^*$ still defined with respect to degree $d$.
For a polynomial $p$ zero-free on $\overline\D$, let
$\zeta_1,\ldots,\zeta_s$ be its zeros, counted with multiplicity, where
$s=\deg p$. Set
\[
 a_j=\begin{cases}
  1/\overline{\zeta_j},&1\le j\le s,\\
  0,&s<j\le d.
 \end{cases}
\]
Factorization gives
\begin{equation}\label{eq:blaschke}
 \frac{p^*(v)}{p(v)}
 =\frac{\overline{p(0)}}{p(0)}
   \prod_{j=1}^d\frac{v-a_j}{1-\bar a_jv},
 \qquad |a_j|<1.
\end{equation}
On $v=e^{i\theta}$,
\begin{equation}\label{eq:poisson-derivative}
 \frac{d}{d\theta}\arg\frac{p^*(e^{i\theta})}{p(e^{i\theta})}
 =\sum_{j=1}^d\frac{1-|a_j|^2}{|e^{i\theta}-a_j|^2}>0,
\end{equation}
and the total increment is $2\pi d$.  Hence $p^*+\sigma p$ has exactly $d$
simple zeros on $\T$.

\begin{lemma}[Positive-real-part criterion for interlacing]\label{lem:stable}
Fix $\sigma\in\{\pm1\}$, and define $\Pi_\tau$ by
\eqref{eq:normalized-pencil}.  Let $J_0,J_1$ be real polynomials of degree at most $d$, with reversal
taken with respect to $d$, and assume $J_0(0)=J_1(0)=1$.  Suppose $J_0$ is
zero-free on
$\overline\D$ and
\[
 \Re\frac{J_1(v)}{J_0(v)}>0\qquad(v\in\overline\D).
\]
Then every member of \eqref{eq:normalized-pencil} has exactly $d$
simple zeros on $\T$, and the two generating polynomials strictly interlace on $\T$.
\end{lemma}
\begin{proof}
For finite real $\tau$, the polynomial
$J_0-i\tau J_1=J_0(1-i\tau J_1/J_0)$ is zero-free on $\overline\D$: a zero
of the last factor for $\tau\ne0$ would make $J_1/J_0$ purely imaginary.
Since
$\Pi_\tau=(J_0-i\tau J_1)^*+\sigma(J_0-i\tau J_1)$, equations
\eqref{eq:blaschke}--\eqref{eq:poisson-derivative} give exactly $d$ simple zeros on $\T$ for every
$\tau\in\mathbb R$.  The strict positivity of the real part also makes $J_1$
zero-free.  Applying \eqref{eq:blaschke}--\eqref{eq:poisson-derivative} with
$p=J_1$ and with sign $-\sigma$ gives the polynomial corresponding to
$\tau=\infty$.

Each generator $G$ satisfies $G^*=\sigma G$. The common Cayley substitution
\[
 G(v)\longmapsto (x+iy)^dG\!\left(\frac{x-iy}{x+iy}\right),
\]
followed by multiplication by $1$ when $\sigma=1$ and by $-i$ when
$\sigma=-1$, therefore gives real binary forms of degree $d$.
The two forms are linearly independent over $\mathbb R$: before the
invertible transformation, the first generator is a nonzero real polynomial,
whereas the second is $i$ times a nonzero real polynomial.
The preceding argument shows that every nonzero real linear
combination has $d$ simple real projective zeros.
Lemma~\ref{lem:projective-obreschkoff} gives strict interlacing on the
real projective line, which the inverse Cayley map transfers to $\T$.
\end{proof}

The relevant Hermite--Biehler and Obreschkoff formulations are given in
\cite[Theorems~9--10]{BorceaBrandenCircular2009} and
\cite{Obreschkoff1963}.  If one pencil member has a zero off $\T$,
Lemma~\ref{lem:projective-obreschkoff} implies that the Cayley transforms of
the two generators do not weakly interlace on $\mathbb{RP}^1$.

\subsection{A zero off the unit circle above \texorpdfstring{$\pi/2$}{pi/2}}
\begin{lemma}[A bound for the quotient $J^*/J$]\label{lem:contraction}
If $J$ has degree at most $d$, its reversal is taken with respect to $d$,
and $J$ is zero-free on $|v|\le R_\ast$ for some
$R_\ast>1$, then for
$0<r_{\mathrm{in}}<1$,
\begin{equation}\label{eq:contraction}
 \sup_{|v|\le r_{\mathrm{in}}}\left|\frac{J^*(v)}{J(v)}\right|
 \le\left(\frac{r_{\mathrm{in}}+R_\ast^{-1}}{1+r_{\mathrm{in}}R_\ast^{-1}}\right)^d.
\end{equation}
In particular,
\[
 \sup_{|v|\le r_{\mathrm{in}}}\left|\frac{J^*(v)}{J(v)}\right|
 \le \exp\!\left(-\frac{R_\ast-1}{R_\ast+1}d(1-r_{\mathrm{in}})\right).
\]
\end{lemma}
\begin{proof}
All Blaschke parameters in \eqref{eq:blaschke} satisfy
$|a_j|<R_\ast^{-1}$.
The pseudohyperbolic triangle inequality gives
\[
 \left|\frac{v-a}{1-\bar av}\right|
 \le \frac{|v|+|a|}{1+|v||a|}
 \le \frac{r_{\mathrm{in}}+R_\ast^{-1}}
              {1+r_{\mathrm{in}}R_\ast^{-1}}.
\]
Apply this bound to every factor and multiply the resulting $d$ inequalities.
For $0\le r<1$,
\[
 \frac{r+R_\ast^{-1}}{1+rR_\ast^{-1}}
 =1-\frac{(1-r)(1-R_\ast^{-1})}{1+rR_\ast^{-1}}
 \le \exp\!\left(-\frac{R_\ast-1}{R_\ast+1}(1-r)\right).
\]
Taking $r=r_{\mathrm{in}}$ proves the exponential bound.
\end{proof}

\begin{lemma}[A zero away from the unit circle above $\pi/2$]\label{lem:unstable}
Let $d_m\to\infty$, and let $J_{0,m},J_{1,m}$ be real polynomials of
degree at most $d_m$, with reversal taken with respect to $d_m$, and both
normalized to $1$ at zero and zero-free on one fixed disk
$|v|\le R_\ast$, where $R_\ast>1$.  Fix $X>\pi/2$, let
$x_m\in(\pi/2,X]$, put $\eta_m:=x_m-\pi/2$, and suppose
\begin{equation}\label{eq:relative-limit}
 \sup_{|v|\le R_\ast}\left|
 \frac{J_{1,m}(v)}{J_{0,m}(v)}-e^{-x_mv}\right|=o(\eta_m).
\end{equation}
Assume also
\begin{equation}\label{eq:shrinking-contour-rate}
 \frac{d_m\eta_m}
 {1+\max\{0,\log(1/\eta_m)\}}\longrightarrow\infty.
\end{equation}
For either choice $\sigma_m\in\{\pm1\}$, let $\Pi_{\tau,m}$ denote the
polynomial in~\eqref{eq:normalized-pencil} with
$d=d_m$, $J_j=J_{j,m}$, and $\sigma=\sigma_m$.  Then $\Pi_{1,m}$ has
a zero in $\D$ for all sufficiently large $m$.
\end{lemma}
\begin{proof}
The exact identity is
\begin{equation}\label{eq:rouche-identity}
 \frac{\sigma_m\Pi_{1,m}}{J_{0,m}}
 =1-i\frac{J_{1,m}}{J_{0,m}}
  +\sigma_m\frac{J_{0,m}^*}{J_{0,m}}
  +i\sigma_m\frac{J_{1,m}}{J_{0,m}}
                  \frac{J_{1,m}^*}{J_{1,m}}.
\end{equation}
The function $f_m(v):=1-ie^{-x_mv}$ has the simple zero
\[
 v_m:=\frac{\pi i}{2x_m}\in\D,
 \qquad 1-|v_m|=\frac{\eta_m}{x_m}\asymp_X\eta_m.
\]
Let $C_m$ be the circle centered at $v_m$ with radius
$\eta_m/(4X^2)$. Since $X>\pi/2>1$ and $\eta_m<X$, its interior lies in
$|v|\le1-3\eta_m/(4X)$ and contains no other zero of $f_m$.
Indeed, the distance between consecutive model zeros is $2\pi/x_m\ge2\pi/X$,
whereas the radius is less than $1/(4X)$.
On $C_m$, write $v=v_m+h$. Then
$f_m(v)=1-e^{-x_mh}$ and $|x_mh|\le\eta_m/(4X)<1/4$, so
\[
 |f_m(v)|\ge\tfrac12|x_mh|
 \ge\frac{\pi\eta_m}{16X^2}.
\]
The first two terms of \eqref{eq:rouche-identity} differ from $f_m$ by
$o(\eta_m)$. Equation~\eqref{eq:relative-limit} also makes
$J_{1,m}/J_{0,m}$ uniformly bounded on $C_m$, since $x_m\le X$.
The exponential bound in Lemma~\ref{lem:contraction} and
$|v|\le1-3\eta_m/(4X)$ bound the last two terms of~\eqref{eq:rouche-identity} by
$O(\exp(-c_{X,R_\ast}d_m\eta_m))$.
Condition~\eqref{eq:shrinking-contour-rate} makes this $o(\eta_m)$.
Rouch\'e's theorem gives one zero of
$\Pi_{1,m}/J_{0,m}$, and hence of $\Pi_{1,m}$, inside $C_m$.
\end{proof}

For sampling polynomials, equations~\eqref{eq:pullback} and~\eqref{eq:gain}
transfer this zero to a zero in $\D$ of the pencil member with coefficient
\[
 U=\frac{I_m^{[r_m]}}{I_n^{[r_m]}}>0.
\]

\subsection{Zeros off the unit circle above \texorpdfstring{$\pi$}{pi}}
\begin{lemma}[Zeros off the unit circle above $\pi$]\label{lem:same-parity-unstable}
Let $d_m\to\infty$, and let $J_{0,m},J_{1,m}$ be real polynomials of degree
at most $d_m$, normalized to $1$ at zero and zero-free on a fixed disk
$|v|\le R_\ast$, where $R_\ast>1$. Fix $X>\pi$, and suppose that
\[
 0<\eta_m<\pi,\qquad \pi+\eta_m\le x_m\le X.
\]
Assume
\[
 \sup_{|v|\le R_\ast}
 \left|\frac{J_{1,m}(v)}{J_{0,m}(v)}-e^{-x_mv}\right|=o(\eta_m)
\]
and
\[
 \frac{d_m\eta_m}{1+\max\{0,\log(1/\eta_m)\}}
 \longrightarrow\infty.
\]
Put $S_m=J_{0,m}+J_{1,m}$. For either choice $\sigma_m\in\{1,-1\}$,
the polynomial $S_m^*+\sigma_m S_m$, with reversal taken with respect
to degree $d_m$, has two distinct nonreal zeros in the open unit disk
and at least four zeros off the unit circle for all sufficiently large $m$.
\end{lemma}
\begin{proof}
Dividing $S_m^*+\sigma_m S_m$ by $\sigma_m J_{0,m}$, we obtain
\[
 1+\frac{J_{1,m}}{J_{0,m}}+\sigma_m
 \left(\frac{J_{0,m}^*}{J_{0,m}}+
 \frac{J_{1,m}}{J_{0,m}}\frac{J_{1,m}^*}{J_{1,m}}\right).
\]
The function $g_m(v)=1+e^{-x_mv}$ has simple zeros at
$v_{\pm,m}=\pm i\pi/x_m$. The disks centered at these points with radius
$\eta_m/(4\pi X)$ are disjoint, avoid the real axis, lie in
$|v|\le1-3\eta_m/(4X)$, and contain no other zero of $g_m$:
the centers are at distance at least $\eta_m/X$ from the unit circle
and at least $\pi/X$ from the real axis, and consecutive model zeros
are separated by at least $2\pi/X$.

On either boundary, writing $v=v_{\pm,m}+h$, we have
$|x_mh|<1/4$, so
\[
 |g_m(v)|=|1-e^{-x_mh}|\ge\frac{x_m|h|}{2}
 \ge\frac{\eta_m}{8X}.
\]
The assumed quotient estimate gives an error $o(\eta_m)$ and bounds
$J_{1,m}/J_{0,m}$ uniformly. The exponential bound in Lemma~\ref{lem:contraction}
bounds the two reciprocal terms by
\[
 O(e^{-cd_m\eta_m})=o(\eta_m)
\]
for some $c>0$ depending only on $X$ and $R_\ast$.
Rouch\'e's theorem therefore gives one zero in each disk.
Their reciprocal conjugates are two further distinct zeros outside
the closed unit disk, by self-inversivity.
\end{proof}

\section{Comparison of derivative orders}\label{sec:analytic}

\subsection{One derivative order}\label{sec:packet}

We estimate the quotient $J_n^{[r_m]}/J_m^{[r_m]}$ for $n\ge m$.
We first prove that $J_n^{[r_n]}$ has no zeros on a fixed disk of radius
greater than one and estimate its logarithm. The exact identity~\eqref{eq:J-transport} then expresses
$J_n^{[r_m]}$ in terms of $J_n^{[r_n]}$. Comparing this expression with
$J_m^{[r_m]}$ gives Theorem~\ref{thm:response}. The contour and tail
estimates are proved in Appendix~\ref{app:saddle} by the saddle-point
method, with error bounds uniform in the stated parameter ranges;
see \cite[\S2.4(iv)]{DLMFSaddle} and \cite{Temme2013}.

Fix $m$ in the sequence \eqref{eq:regime}, and write $d:=d_m$ and
$\delta:=\delta_m$.  Then $d\le\beta_+m$ and
$0<\delta\le\delta_{\max}$.  For any real $n\ge m$, let
$u=r_{n,d,\delta}$.  Since $u\ge r_{m,d,\delta}=r_m$, the assumption
$\delta r_m\to\infty$ implies $\delta u\to\infty$ uniformly in
$n\ge m$.

Choose fixed nested radii
\begin{equation}\label{eq:radii}
 1<R_1<R_2<R_3<R_4,
 \qquad (R_4-1)\beta_+<1/2.
\end{equation}
The local phase and its critical point are constructed for $|v|\le R_4$.
We prove that $J_n^{[r_n]}$ is zero-free on $|v|\le R_3$ and estimate
$\log J_n^{[r_n]}$ on $|v|\le R_2$.  After applying
\eqref{eq:J-transport}, we estimate
$\log(J_n^{[r_m]}/J_m^{[r_m]})$ on $|v|\le R_1$.
Cauchy's estimate gives derivative bounds on each fixed smaller
concentric closed disk.  The strict inequalities between the radii provide
room for these changes of variable and Cauchy estimates; their particular
values play no role in either threshold.

\subsection{Parametrization by the saddle point}
Parametrize the real order by the saddle point:
\begin{equation}\label{eq:order-map}
 n(u):=u\left(\Omega(u)-\alpha-\frac{d\delta}{2}\coth(\delta u)\right),
 \qquad u\ge r_m.
\end{equation}
The factor in parentheses in~\eqref{eq:order-map} is increasing in $u$
and equals $m/r_m>0$ at $u=r_m$. Hence $n(u)\ge m$ for $u\ge r_m$.
Differentiation gives
\begin{equation}\label{eq:order-derivative}
 n'(u)=\frac{n(u)}{u}+2u\Omega(u)
       +\frac{d\delta^2u}{2}\csch^2(\delta u)>0.
\end{equation}
Since $n(r_m)=m$, $n'(u)>0$, and $n(u)\to\infty$ as $u\to\infty$, the map
$u\mapsto n(u)$ is a bijection from $[r_m,\infty)$ onto $[m,\infty)$.
Retain the notation $\rho(u)=e^{-\delta u}$ from
Section~\ref{sec:finite}, and set
\begin{equation}\label{eq:local-scales}
 \lambda(u):=\frac{d\delta}{2\Omega(u)\sinh(\delta u)}.
\end{equation}
The saddle-point equation and the elementary inequalities
$s\coth s\ge1$, $s/\sinh s\le1$, $\coth s\le1+s^{-1}$ for $s>0$ give
\begin{align}
 &\frac{n(u)}{u},\ \alpha,\ \frac{d\delta}{2}\le\Omega(u),
 \qquad \frac{n(u)+d}{u^2\Omega(u)}\le\frac{1+\beta_+}{u},\label{eq:center-bounds}\\
 &0<\lambda(u)\le\sech(\delta u)\le2\rho(u),\qquad
 \Omega(u)\lambda(u)^2\le C d\delta\rho(u)^2,\label{eq:V-bound}\\
 &\frac{\lambda'(u)}{\lambda(u)}=-2-\delta\coth(\delta u),\qquad
 \frac{d}{du}\log\!\bigl(\Omega(u)\lambda(u)^2\bigr)
 =-2-2\delta\coth(\delta u)\le-2.
 \label{eq:V-decay}
\end{align}
The constant in~\eqref{eq:V-bound} is uniform once $\delta u$ is large.
We keep the factor $\delta$ because it cancels the factor $1/\delta$
in the bound for $r_n-r_m$ used in the proof of
Theorem~\ref{thm:response}.
Also $n'(u)=O_{\beta_+,\delta_{\max}}(u\Omega(u))$; the term
$\frac{d\delta^2u}{2}\csch^2(\delta u)$ in
\eqref{eq:order-derivative} is at most $d/(2u)$.

Let
\begin{equation}\label{eq:real-phase}
 \Theta_u(t):=n(u)\log t+\alpha t-\gamma e^{2t}+d\log C_u(t).
\end{equation}
For $t=u+y$, define the phase $\Phi_u$ and the factor $M_u$ as follows.  Here $\Log(1+y/u)$ uses the right-half-plane
branch, while $\Log M_u$ is the local branch that vanishes at $y=0$:
\begin{align}
 \Phi_u(y,v):={}&n(u)\Log(1+y/u)+\alpha y
       -\frac{\Omega(u)}2(e^{2y}-1)
       +d\Log M_u(y,v),\label{eq:exact-phase}\\
 M_u(y,v):={}&\cosh(\delta y/2)\notag\\
 &+\bigl(\coth(\delta u)-v\csch(\delta u)\bigr)\sinh(\delta y/2).
 \label{eq:M-factor}
\end{align}
Equivalently,
\[
 M_u(y,v)=\frac{B_u(u+y,v)}{C_u(u)}.
\]
For real $y$ with $u+y>0$ in the local domain of $\Phi_u$,
\[
 \Phi_u(y,0)=\Theta_u(u+y)-\Theta_u(u).
\]
The amplitude $h$ is not included in $\Phi_u$.
For each fixed complex rectangle in $y$ contained in the strip $|\Im y|<\pi/4$ from Definition~\ref{def:kernel},
\begin{align*}
 M_u(y,v)&=e^{\delta y/2}
 \left[1+\frac{\coth(\delta u)-v\csch(\delta u)-1}{2}
 (1-e^{-\delta y})\right],\\
 \coth(\delta u)-v\csch(\delta u)&=1+O(\rho(u)).
\end{align*}
These estimates hold uniformly on $|v|\le R_4$.  Since $\delta\le\delta_{\max}$, the bracket tends to
$1$ uniformly on that rectangle.  Hence these local logarithms exist
for all sufficiently large $m$, independently of $u\ge r_m$.

\begin{lemma}[Local phase and saddle]\label{lem:local}
Fix $H<\infty$ and $0<\eta<\pi/4$.  Uniformly for
$|\Re y|\le H$, $|\Im y|\le\pi/4-\eta$, and $|v|\le R_4$,
\begin{equation}\label{eq:normal-form}
 \Phi_u(y,v)=\Omega(u)\left[(1-\lambda(u)v)y-\frac{e^{2y}-1}{2}\right]
          +\mathcal E_u(y,v),
\end{equation}
where $\mathcal E_u(0,v)=\partial_y\mathcal E_u(0,v)=0$ and
\begin{equation}\label{eq:normal-remainder}
 |\partial_y^2\mathcal E_u|\le
 C_{H,\eta}\left(\frac{\Omega(u)}u+d\delta^2\rho(u)\right).
\end{equation}
For all sufficiently large $m$ and $|v|\le R_4$, the equation
$\partial_y\Phi_u(y,v)=0$ has exactly one solution in
$|y|<(R_4+2)\lambda(u)$, denoted by $y_u(v)$.
This solution is analytic in $v$, with $y_u(0)=0$ and
$|y_u(v)|\le C\lambda(u)$.  Put
\begin{equation}\label{eq:action-curvature}
 \widehat\Phi_u(v):=\Phi_u(y_u(v),v),\qquad
 \kappa_u(v):=-\partial_y^2\Phi_u(y_u(v),v).
\end{equation}
In the $u$-derivative below, $d$ and $\delta$ are held fixed and
$n=n(u)$. Uniformly for $|v|\le R_3$,
\begin{align}
 &\Re\kappa_u(v)\ge c\Omega(u),\qquad |\kappa_u(v)|\le C\Omega(u),
 \qquad \widehat\Phi_u(0)=0,\label{eq:curvature-coercivity}\\
 &\frac{\kappa_u(v)}{\kappa_u(0)}=1+O_{\delta_{\max}}(\lambda(u)),\label{eq:curvature-ratio}\\
 &|\widehat\Phi_u(v)|+|\partial_v\widehat\Phi_u(v)|
       +|\partial_u\widehat\Phi_u(v)|\le C_{\beta_+,\delta_{\max}}\Omega(u)\lambda(u)^2.
 \label{eq:action-variation}
\end{align}
The constants are uniform over all $u\ge r_m$; no positive lower bound
on $\delta$ is required.
\end{lemma}

The proof is given in Appendix~\ref{app:saddle}.

\begin{proposition}[Uniform asymptotics of the auxiliary polynomial]\label{prop:packet}
For the parameters above and all sufficiently large $m$, the
polynomials $J_{n(u)}^{[u]}$ are zero-free on $|v|\le R_3$, uniformly
for every real $n(u)\ge m$.  With analytic logarithms normalized at zero,
\begin{equation}\label{eq:packet-log}
 \log J_{n(u)}^{[u]}(v)
 =\widehat\Phi_u(v)+\frac12\Log\frac{\kappa_u(0)}{\kappa_u(v)}
                       +O(\Omega(u)^{-1/2})
 \qquad (|v|\le R_2).
\end{equation}
For every fixed integer $q\ge0$, the error and its first $q$
derivatives with respect to $v$ are $O(\Omega(u)^{-1/2})$ on
$|v|\le R_2$. The error constants depend only on the fixed kernel,
$\beta_+,\delta_{\max}$, the radii, and $q$.
\end{proposition}

The proof is given in Appendix~\ref{app:saddle}.

\subsection{The critical values need not be small}

The critical value $\widehat\Phi_u(v)$ in~\eqref{eq:packet-log} cannot
in general be absorbed into an $o(1)$ error.  For example, take a fixed
$0<\delta<1$ and $d_m/m\to\beta>0$.  With $u=r_m$ and $v=1$, the saddle equation
$\partial_y\Phi_u(y_u(1),1)=0$ and
\eqref{eq:normal-form}--\eqref{eq:normal-remainder} give
\[
 y_{r_m}(1)=-\left(\frac12+o(1)\right)\lambda(r_m),\qquad
 \widehat\Phi_{r_m}(1)=\left(\frac14+o(1)\right)
 \Omega(r_m)\lambda(r_m)^2.
\]
Since $m/r_m=o(d_m)$, the saddle equation gives
$\Omega(r_m)\sim d_m\delta/2$. Hence
$e^{-\delta r_m}\sim(4\gamma/(d_m\delta))^{\delta/2}$ and
$\lambda(r_m)\sim2e^{-\delta r_m}$, so
$\Omega(r_m)\lambda(r_m)^2\asymp m^{1-\delta}$.  Thus $\widehat\Phi_{r_m}(1)$ can
diverge.  We therefore retain the critical values in~\eqref{eq:packet-log}
and estimate their difference after the change of coordinate
\eqref{eq:J-transport}.

\subsection{M\"obius change between the two saddle-point coordinates}\label{sec:transport}
For $n\ge m$, put $r:=r_m$ and $u:=r_n$. Thus
$\rho(r)=\rho_m$ and $\rho(u)=\rho_n$. Set
\begin{equation}\label{eq:transport-data}
 \chi:=\frac{\rho(r)-\rho(u)}{1-\rho(r)\rho(u)}
       =\frac{x_{m,n}}{d}.
\end{equation}
Here $0\le\chi<\rho(r)\to0$ uniformly in $n$, and $b_\chi$ is the disk automorphism from~\eqref{eq:disk-map}.
Comparison of the two coefficients of $e^{\pm\delta t/2}$ gives
\begin{equation}\label{eq:B-transport}
 B_r(t,v)=\frac{1-\rho(r)\rho(u)}{1-\rho(u)^2}
          (1-\chi v)B_u(t,b_\chi(v)).
\end{equation}
Raise both sides of this identity to the $d$th power and integrate against
$t^n\mathcal K(t)$.  Divide the resulting identity by its value at $v=0$.
The factor independent of $v$ cancels, and the definitions of
$J_n^{[r]}$ and $J_n^{[u]}$ give
\begin{equation}\label{eq:J-transport}
 J_n^{[r]}(v)=(1-\chi v)^d
       \frac{J_n^{[u]}(b_\chi(v))}{J_n^{[u]}(-\chi)}.
\end{equation}
The denominator is positive: on the positive real axis
$B_u(t,-\chi)=C_u(t)(1-\chi q_u(t))>0$.
The normalization at $v=0$ is preserved.

Since $0\le\chi<\rho(r)\to0$, for $j=1,2$ and all sufficiently large $m$,
\[
 |b_\chi(v)|\le\frac{R_j+\chi}{1-\chi R_j}<R_{j+1}
 \qquad (|v|\le R_j),
\]
uniformly in $n$. The factor $1-\chi v$ is nonzero on $|v|\le R_2$.
The inclusion for $j=1$ is used when \eqref{eq:packet-log} is inserted into
\eqref{eq:log-transport}.
Proposition~\ref{prop:packet}
and~\eqref{eq:J-transport} show
that both auxiliary polynomials $J_m^{[r]}$ and $J_n^{[r]}$ in the coordinate
attached to $r_m$ are zero-free on a fixed disk containing $|v|\le R_2$.
Hence the ratio admits a unique analytic logarithm on this disk, normalized
to vanish at $v=0$.  Taking logarithms in~\eqref{eq:J-transport} and subtracting
$\log J_m^{[r]}$ gives
\begin{align}\label{eq:log-transport}
 \log\frac{J_n^{[r]}(v)}{J_m^{[r]}(v)}
 ={}&d\Log(1-\chi v)+\log J_n^{[u]}(b_\chi(v))\notag\\
 &-\log J_n^{[u]}(-\chi)-\log J_m^{[r]}(v).
\end{align}
Normalization at zero removes any ambiguity by integer multiples of
$2\pi i$.

\begin{proposition}[Error after the change of disk coordinate]\label{prop:transport}
Uniformly over all real $n\ge m$,
\begin{equation}\label{eq:transport-error}
 \sup_{|v|\le R_1}
 \left|\log\frac{J_n^{[r]}(v)}{J_m^{[r]}(v)}-d\Log(1-\chi v)\right|
 \le C\{\Omega(r_m)\lambda(r_m)^2\min(r_n-r_m,1)
                +\lambda(r_m)+\Omega(r_m)^{-1/2}\}.
\end{equation}
For every fixed integer $q\ge1$, the same bound holds after applying
$\partial_v^q$ to the expression inside the absolute value on each fixed
smaller concentric closed disk, with a constant that may also depend
on $q$ and on that disk.
\end{proposition}

The proof is given in Appendix~\ref{app:saddle}.

\subsection{Uniform exponential comparison}
\begin{theorem}[Uniform exponential comparison]\label{thm:response}
Assume the kernel hypotheses of Definition~\ref{def:kernel} and the regime
\eqref{eq:regime}. For all sufficiently large $m$, the polynomials
$J_n^{[r_m]}$ are zero-free on $|v|\le R_2$, uniformly for all real $n\ge m$.

For each fixed $X<\infty$, with the analytic logarithm normalized to
vanish at $v=0$,
\begin{equation}\label{eq:response}
 \log\frac{J_n^{[r_m]}(v)}{J_m^{[r_m]}(v)}
 =-x_{m,n}v+O_X(\varepsilon_m)
 \quad(|v|\le R_1),
\end{equation}
uniformly for all real $n\ge m$ satisfying $0\le x_{m,n}\le X$.
For every fixed $q\ge0$, the same estimate holds after applying
$\partial_v^j$, $0\le j\le q$, on each fixed smaller concentric closed
disk, with constants allowed to depend on $q$ and on that disk. If
$x_{m,\infty}$ is
bounded, one fixed $X$ covers all $n\ge m$.
\end{theorem}

\begin{proof}
The zero-freeness follows from Proposition~\ref{prop:packet} and
\eqref{eq:J-transport}, as shown in Section~\ref{sec:transport}.
Write $x:=x_{m,n}=d\chi$.  Since $x_{m,\infty}=d\rho(r)$ and
$\rho(u)=\rho(r) e^{-\delta(u-r)}$, the definition of $\chi$ gives directly
\[
 e^{-\delta(u-r)}=\frac{1-x/x_{m,\infty}}{1-\rho(r) x/d}.
\]
Hence
\begin{equation}\label{eq:inverse-shift}
 u-r=\frac1\delta\log\frac{1-\rho(r) x/d}{1-x/x_{m,\infty}},
 \qquad 0\le x<x_{m,\infty}.
\end{equation}
If $x_{m,\infty}\ge2X$, then
\[
 u-r\le\frac{2x}{\delta x_{m,\infty}},\qquad
 \Omega(r)\lambda(r)^2\min(u-r,1)\le\Omega(r)\lambda(r)^2(u-r)
 \le C d\delta\rho(r)^2\frac{2x}{\delta d\rho(r)}
 \le C_X\rho(r).
\]
The factor $\delta$ cancels, so the constant in this bound is
independent of a positive lower bound for $\delta_m$.
If instead $x_{m,\infty}<2X$, then
\[
 \Omega(r)\lambda(r)^2\le C d\delta\rho(r)^2
 =C\delta x_{m,\infty}\rho(r)\le C_{\delta_{\max},X}\rho(r),
\]
and no upper bound on the saddle displacement is needed.
By~\eqref{eq:V-bound} and Proposition~\ref{prop:transport}, in both
cases the remainder in~\eqref{eq:transport-error} is
$O_X(\rho(r)+\Omega(r)^{-1/2})$.
Finally $\chi=x/d$ and, uniformly on the fixed disk,
\[
 d\Log(1-\chi v)=-xv+O_X(d^{-1}).
\]
At the base saddle, $\coth s\le1+s^{-1}$ gives
\[
 \Omega(r_m)\le\frac{m+d/2}{r_m}+\alpha+\frac{d\delta}{2}=O(m).
\]
Since $d\asymp m$, it follows that
$d^{-1}=o(\Omega(r_m)^{-1/2})$.
This proves~\eqref{eq:response} on $|v|\le R_1$.  Cauchy's estimate
from $|v|\le R_1$ to each fixed smaller concentric closed disk gives the
same $O_X(\varepsilon_m)$ bound for every fixed number of $v$-derivatives,
with constants depending also on that disk and on the number of derivatives,
without differentiating again with respect to the saddle location.
\end{proof}

Exponentiating~\eqref{eq:response} also gives
\begin{equation}\label{eq:response-additive}
 \sup_{|v|\le R_1}
 \left|\frac{J_n^{[r_m]}(v)}{J_m^{[r_m]}(v)}-e^{-x_{m,n}v}\right|
 \le C_X\varepsilon_m.
\end{equation}
For bounded $x$, both $e^{-xv}$ and its reciprocal are uniformly bounded
on the fixed disk.  Applying $|e^z-1|\le |z|e^{|z|}$ to the error in
\eqref{eq:response} gives \eqref{eq:response-additive}.  This is the form
used in Proposition~\ref{prop:phase} and Theorem~\ref{thm:filter-cone}.

\section{Real pencils and nonnegative sums}\label{sec:thresholds}

We first prove the $\pi/2$ threshold for opposite-parity pairs, using
Lemma~\ref{lem:stable} and Theorem~\ref{thm:response}. We then prove the
$\pi$ threshold for nonnegative combinations of sampling polynomials
whose derivative orders have one parity.
The precise error margins and the constructions of off-circle zeros are
given below.

Under~\eqref{eq:regime}, every positive sequence $\eta_m$ satisfying
$\eta_m/\varepsilon_m\to\infty$ also satisfies~\eqref{eq:shrinking-contour-rate}.
Indeed, $d_m\asymp m$ and $\Omega(r_m)=O(m)$ by the proof of
Theorem~\ref{thm:response}, so $\varepsilon_m\ge c m^{-1/2}$ and
$\eta_m\sqrt m\to\infty$. Eventually
$\log(1/\eta_m)\le\tfrac12\log m$, and hence
\[
 \frac{d_m\eta_m}{1+\max\{0,\log(1/\eta_m)\}}
 \ge c\frac{\sqrt m}{1+\log m}(\eta_m\sqrt m)\longrightarrow\infty.
\]

\subsection{Opposite-parity pencils: the threshold \texorpdfstring{$\pi/2$}{pi/2}}
\begin{proposition}[Quantitative $\pi/2$ threshold]\label{prop:phase}
Under the hypotheses of Theorem~\ref{thm:response}:
\begin{enumerate}
\item For all sufficiently large $m$, every polynomial
$P_{d_m,n,\delta_m}[F]$, with integer $n\ge m$, has exactly $d_m$
simple zeros on $\T$.
\end{enumerate}
Fix $X<\infty$ and let $0<\eta_m<\pi/2$ satisfy
$\eta_m/\varepsilon_m\to\infty$. For all sufficiently large $m$:
\begin{enumerate}
\setcounter{enumi}{1}
\item For every positive odd $\ell$ with
$x_{m,m+\ell}\le\pi/2-\eta_m$, every member of the pencil
\eqref{eq:physical-pencil} has exactly $d_m$ simple zeros on $\T$.
\item For every positive odd $\ell$ satisfying
\[
 \pi/2+\eta_m\le x_{m,m+\ell}\le X,
\]
there exists a finite real $U$ for which the polynomial in
\eqref{eq:physical-pencil} has a zero off $\T$. The Cayley transforms of
the two generators do not weakly interlace.
\end{enumerate}
If $x_{m,\infty}\le\pi/2-\eta_m$, then $\ell_m^{\rm fail}=\infty$ for all
sufficiently large $m$.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:response}, $J_n^{[r_m]}$ is zero-free on
$|v|\le R_2$, uniformly for all $n\ge m$. Equation~\eqref{eq:pullback}
with $u=r_m$ and \eqref{eq:blaschke}--\eqref{eq:poisson-derivative}
give part~(1).

Apply Theorem~\ref{thm:response} with $X=\pi/2$.  If
$0\le x\le\pi/2-\eta_m$ and $|v|\le1$,
\[
 \Re e^{-xv}\ge e^{-\pi/2}\sin\eta_m\asymp\eta_m.
\]
Equation~\eqref{eq:response-additive} then has error
$O(\varepsilon_m)=o(\eta_m)$, so Lemma~\ref{lem:stable} and~\eqref{eq:pullback} give the conclusions
in this range.

For $x_{m,m+\ell}\ge\pi/2+\eta_m$, put
$x_m:=x_{m,m+\ell}$ and
$\widetilde\eta_m:=x_m-\pi/2\ge\eta_m$.
The zero-freeness in Theorem~\ref{thm:response} and
\eqref{eq:response-additive}, with
$\varepsilon_m=o(\widetilde\eta_m)$, give
\eqref{eq:relative-limit} with $R_\ast=R_1$.  The observation at the start of this section, applied to
$\widetilde\eta_m$, gives~\eqref{eq:shrinking-contour-rate}.
Lemma~\ref{lem:unstable} supplies the
zero not on the unit circle.  The finite coefficient is given by \eqref{eq:gain}, and the
noninterlacing conclusion follows directly from
Lemma~\ref{lem:projective-obreschkoff}.

If $x_{m,\infty}\le\pi/2-\eta_m$, every later value $x_{m,n}$ is at most $\pi/2-\eta_m$, so the same lower bound on $m$ works simultaneously for all odd
gaps.
\end{proof}

\subsection{Same-parity families: the threshold \texorpdfstring{$\pi$}{pi}}\label{sec:filters}
\begin{lemma}[A half-plane criterion for nonnegative sums]\label{lem:positive-sector}
Let $d\ge2$ be an integer, and let $J_{\mathrm{ref}}$ be a real polynomial
of degree at most $d$, with
reversal taken with respect to $d$, normalized by $J_{\mathrm{ref}}(0)=1$,
and suppose that it is zero-free on $\overline\D$.  Let $N\ge1$ be an integer and
suppose that real polynomials $J_1,\ldots,J_N$ of degree at most $d$, with the
same reversal degree, satisfy $J_j(0)=1$ and are zero-free on $\overline\D$.
The list may include $J_{\mathrm{ref}}$ itself.  For $1\le j\le N$, choose the
analytic branch of $\log(J_j/J_{\mathrm{ref}})$ that vanishes at $v=0$, and
assume that $e_{\mathrm{loc}}\ge0$ and
\[
 x_j\in[x_-,x_+],\qquad
 \left|\log\frac{J_j(v)}{J_{\mathrm{ref}}(v)}+x_jv\right|
 \le e_{\mathrm{loc}}
 \quad(v\in\overline\D).
\]
If $(x_+-x_-)/2+e_{\mathrm{loc}}<\pi/2$, then every nonzero combination
$J:=\sum_{j=1}^{N}p_jJ_j$, $p_j\ge0$, is zero-free on
$\overline\D$.  More precisely, after normalizing $\sum_{j=1}^{N}p_j=1$
and writing $x_0:=(x_-+x_+)/2$,
\begin{equation}\label{eq:positive-sector}
 \Re\left(e^{x_0 v}\frac{J(v)}{J_{\mathrm{ref}}(v)}\right)
 \ge e^{-(x_+-x_-)/2-e_{\mathrm{loc}}}
       \cos\left(\frac{x_+-x_-}{2}+e_{\mathrm{loc}}\right)>0.
\end{equation}
Consequently $J^*+\sigma J$, for either $\sigma\in\{1,-1\}$, has exactly
$d$ simple zeros on $\T$.
\end{lemma}
\begin{proof}
For each $j$, write
\[
 e^{x_0 v}\frac{J_j(v)}{J_{\mathrm{ref}}(v)}
 =\exp\left((x_0-x_j)v+
 \log\frac{J_j(v)}{J_{\mathrm{ref}}(v)}+x_jv\right).
\]
The exponent has real part at least $-(x_+-x_-)/2-e_{\mathrm{loc}}$ and
imaginary part of modulus at most $(x_+-x_-)/2+e_{\mathrm{loc}}$.  Its exponential therefore has the lower real-part bound
in~\eqref{eq:positive-sector}; convex averaging preserves the bound.  Thus
$J$ is zero-free on $\overline\D$. The assertion about
$J^*+\sigma J$ now follows from
\eqref{eq:blaschke}--\eqref{eq:poisson-derivative}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:filter-cone}]
Fix $m$ in \eqref{eq:regime} and abbreviate
\[
 I_n:=I_n^{[r_m]},\qquad J_n:=J_n^{[r_m]}.
\]
Let $n_j\ge m$ be integer orders of one parity, and write $\sigma$ for
the common value of $(-1)^{n_j}$. Put
\[
 H(v):=\sum_j a_j I_{n_j}J_{n_j}(v).
\]
The coefficients $a_jI_{n_j}$ are nonnegative and not all zero.
Linearity in \eqref{eq:pullback} gives
\begin{equation}\label{eq:filter-pullback}
 \begin{aligned}
 &(1-\rho_mv)^{d_m}\sum_j a_jP_{d_m,n_j,\delta_m}[F](b_{\rho_m}(v))\\
 &\quad=16\{H^*(v)+\sigma H(v)\}.
 \end{aligned}
\end{equation}
Theorem~\ref{thm:response} gives
\[
 \sup_{|v|\le1}
 \left|\log\frac{J_{n_j}(v)}{J_m(v)}+x_{m,n_j}v\right|
 \le C_X\varepsilon_m
\]
uniformly over all indices with nonzero coefficients. Let $x_-$ and $x_+$
be the smallest and largest of the parameters $x_{m,n_j}$ with $a_j>0$.
For the family $\{J_{n_j}:a_j>0\}$, take $d=d_m$,
$J_{\mathrm{ref}}=J_m$, and $e_{\mathrm{loc}}=C_X\varepsilon_m$ in
Lemma~\ref{lem:positive-sector}.
Zero-freeness follows from Theorem~\ref{thm:response}, and the diameter
bound gives
\[
 \frac{x_+-x_-}{2}+C_X\varepsilon_m
 \le\frac{\pi-\eta_m}{2}+C_X\varepsilon_m<\frac\pi2
\]
for all sufficiently large $m$. Thus the lemma applies to $H$.
The polynomial $H^*+\sigma H$ therefore has $d_m$ simple zeros on $\T$.
Since $b_{\rho_m}$ preserves $\T$ and zero multiplicities, and
$1-\rho_m v\ne0$ on $\T$, equation~\eqref{eq:filter-pullback} gives
the same conclusion for $\sum_j a_jP_{d_m,n_j,\delta_m}[F]$.

Part~(2) follows from part~(1) with $X=\pi$, since
\[
 0\le x_{m,n_j}<x_{m,\infty}\le\pi-\eta_m.
\]

For the last assertion, set $n:=m+L_m$ and $x_m:=x_{m,n}$.
In~\eqref{eq:positive-filter-intro} choose only the two nonzero coefficients
\begin{equation}\label{eq:positive-witness}
 a_0=1,\qquad a_{L_m/2}=\frac{I_m}{I_n}.
\end{equation}
Apply Lemma~\ref{lem:same-parity-unstable} with $J_{0,m}=J_m$,
$J_{1,m}=J_n$, $R_\ast=R_1$, and $x_m=x_{m,n}$.
The zero-freeness in Theorem~\ref{thm:response} and
\eqref{eq:response-additive} verify its hypotheses concerning zero-freeness
and approximation. Its rate condition follows from the observation
at the start of this section.

For this combination, $H=I_m(J_m+J_n)$ and $\sigma=(-1)^m$ in
\eqref{eq:filter-pullback}. Lemma~\ref{lem:same-parity-unstable} gives two
distinct nonreal zeros of $H^*+(-1)^mH$ in the open unit disk.
Equation~\eqref{eq:filter-pullback} and the real disk automorphism
$b_{\rho_m}$ give two distinct nonreal zeros of $P_{m,A}$ in the open unit
disk. Self-inversivity gives their reciprocal conjugates outside the
closed unit disk. Each generating polynomial has simple unit-circle zeros
by Proposition~\ref{prop:phase}.
\end{proof}

Here a common interleaver means a real-rooted polynomial of degree $d_m-1$
whose zeros interlace those of every transformed polynomial, with equality
allowed.

\begin{corollary}[A common interleaver after a Cayley transformation]\label{cor:common-interlacing}
Assume Definition~\ref{def:kernel} and the regime~\eqref{eq:regime}.  Fix
$X<\infty$, and let $0<\eta_m<\pi$ satisfy
$\eta_m/\varepsilon_m\to\infty$.  Let $N\ge1$ and let
$n_1,\ldots,n_N\ge m$ be integer orders of one parity such that
\[
 x_{m,n_j}\in[0,X],\qquad
 \operatorname{diam}\{x_{m,n_1},\ldots,x_{m,n_N}\}\le\pi-\eta_m.
\]
For all sufficiently large $m$, a single Cayley transformation and a common
nonzero scalar normalization transform the polynomials
$P_{d_m,n_j,\delta_m}[F]$ into real polynomials with positive leading
coefficients and a common interleaver. The lower bound on $m$ is
independent of the family, but the Cayley transformation may depend
on it.

If integers $n_m\ge m$ satisfy $n_m\equiv m\pmod2$ and
$x_{m,n_m}\to x>\pi$, then for all sufficiently large $m$ the similarly
normalized transforms of the polynomials of orders $m$ and $n_m$
have no common interleaver.
\end{corollary}
\begin{proof}
Write the finite family as
$P_j:=P_{d_m,n_j,\delta_m}[F]$, where all $n_j$ have the same parity.  Put
$d:=d_m$, and let $\sigma\in\{\pm1\}$ be the common value of
$(-1)^{n_j}$.  We first choose the point of $\T$ corresponding to infinity in the
real coordinate, and a common scalar that makes every transformed
leading coefficient positive.

If $\sigma=1$, the positive integral representation makes every coefficient
of every $P_j$ positive, so $P_j(1)>0$ for all $j$.  Set $\theta_0:=0$.  If $\sigma=-1$, then
$P_j(1)=0$, while pairing the coefficients indexed by $r$ and $d-r$ gives
\[
 P_j'(1)=\sum_{r>d/2}(2r-d)\binom dr
 F^{(n_j)}\!\left(\delta_m\left(r-\frac d2\right)\right)>0,
\]
where the last inequality follows from the positive integral representation.
For real $\theta$, the self-inversive relation makes the functions
\[
 q_j(\theta):=-i e^{-id\theta/2}P_j(e^{i\theta})
\]
real, with $q_j(0)=0$ and $q_j'(0)=P_j'(1)>0$.  Since the
family is finite, one may choose a single sufficiently small $\theta_0>0$
for which $q_j(\theta_0)>0$ for every $j$.

Set $\zeta:=e^{i\theta_0}$ and define $c_\zeta$ as follows; both choices are
independent of $j$:
\[
 c_\zeta:=\begin{cases}
 e^{-id\theta_0/2},&\sigma=1,\\
 -i e^{-id\theta_0/2},&\sigma=-1.
 \end{cases}
\]
In both cases $c_\zeta P_j(\zeta)>0$ for every $j$.  The common Cayley
transforms
\[
 \widetilde P_j(x):=c_\zeta(x+i)^d
 P_j\!\left(\zeta\frac{x-i}{x+i}\right)
\]
have real coefficients: for real $x$, the self-inversive relation gives
\[
 \overline{\widetilde P_j(x)}
 =\overline{c_\zeta}\sigma\zeta^{-d}(x+i)^d
 P_j\!\left(\zeta\frac{x-i}{x+i}\right)=\widetilde P_j(x).
\]
Their leading coefficients are $c_\zeta P_j(\zeta)>0$.
By Theorem~\ref{thm:filter-cone}(1), every nonzero nonnegative combination of the $P_j$ has simple zeros on $\T$,
so every nonnegative combination of the $\widetilde P_j$ is real-rooted.  The criterion
\cite[Theorem~3.6]{ChudnovskySeymour2007} therefore gives a common
interleaver.  This proves the first assertion.

For the last assertion, set
\[
 \eta:=\min\left\{\frac{x-\pi}{3},\frac{\pi}{2}\right\}>0
\]
and choose $X>x+1$.  Then
$\pi+\eta\le x_{m,n_m}\le X$ for all sufficiently large $m$.  Apply the
common Cayley transformation and scalar normalization constructed above to the
pair of orders $m$ and $n_m$.  Since $\varepsilon_m\to0$, one has
$\eta/\varepsilon_m\to\infty$, and Theorem~\ref{thm:filter-cone}(3) gives a
two-term nonnegative linear combination whose transform is not real-rooted.
The two transformed leading coefficients are positive, so the finite-family
criterion cited above implies that this pair cannot have a common interleaver.
\end{proof}

\section{Inverting the comparison parameter \texorpdfstring{$x_{m,n}$}{x(m,n)}}\label{sec:capacity}

The thresholds are stated in terms of $x_{m,n}$, whereas the original
questions concern $\ell_m^{\rm fail}$ and $L_m^+$. We invert the increasing
map $n\mapsto x_{m,n}$ on its range $[0,x_{m,\infty})$. For the
asymptotic formulas, we evaluate the inverse at $\pi/2\pm\eta$ or
$\pi\pm\eta$, with fixed $\eta>0$ chosen so that both values lie in
this range for all sufficiently large $m$.

\subsection{Asymptotics of the base saddle point}
\begin{lemma}[Asymptotics of \texorpdfstring{$r_m,\rho_m,x_{m,\infty}$}{r(m), rho(m), x(m,infinity)}]\label{lem:scales}
Under~\eqref{eq:regime},
\begin{equation}\label{eq:base-scales}
 r_m\sim\tfrac12\log m,\qquad
 \Omega(r_m)\sim\frac{d_m\delta_m}{2},\qquad
 r_m=\tfrac12\log\frac{d_m\delta_m}{4\gamma}+o(1).
\end{equation}
If $x_{m,\infty}\to\infty$, then $\delta_mx_{m,\infty}\to\infty$.
If $x_{m,\infty}$ is bounded, then $\delta_m$ is bounded away from zero,
$\Omega(r_m)\asymp m$, and $\varepsilon_m=O(m^{-1/2})$.
If $x_{m,\infty}\to x_\infty\in(0,\infty)$, then $\delta_m\to2$ and
$\Omega(r_m)/d_m\to1$.
\end{lemma}
\begin{proof}
The function $t\mapsto\Omega(t)-m/t-\alpha$ is strictly increasing, and
its value at $t=r_m$ is positive by the saddle-point equation.  Hence $r_m$ is
at least the positive solution of $2\gamma e^{2t}=m/t+\alpha$, and that
solution is asymptotic to $\frac12\log m$ by taking logarithms.
The upper bound $\Omega(r_m)=O(m)$ from the proof of
Theorem~\ref{thm:response} gives $r_m\le\frac12\log m+O(1)$, proving the
first formula.
Dividing the saddle-point equation by $d_m\delta_m/2$, the terms involving
$m/r_m$ and $\alpha$ have ratios
$2/((d_m/m)\delta_mr_m)$ and $O(1/(m\delta_m))$.  Moreover,
\[
 m\delta_m=\frac{m}{r_m}(\delta_mr_m)\longrightarrow\infty,
\]
because $r_m=O(\log m)=o(m)$ and $\delta_mr_m\to\infty$.  Both ratios
therefore tend to zero, while $\coth(\delta_mr_m)\to1$.
This proves the other formulas in~\eqref{eq:base-scales}.

If $\delta_m>1$, then $\delta_mx_{m,\infty}\ge x_{m,\infty}$.
The standing condition $\delta_mr_m\to\infty$ and
$r_m=O(\log m)$ also imply
\[
 \delta_m\sqrt m=(\delta_mr_m)\frac{\sqrt m}{r_m}\longrightarrow\infty.
\]
On the complementary subsequence $\delta_m\le1$,
\[
 \delta_mx_{m,\infty}=\delta_m d_me^{-\delta_mr_m}
 \ge\delta_m d_me^{-r_m}
 \ge c\delta_m\sqrt m\longrightarrow\infty.
\]
These two estimates prove the assertion when $x_{m,\infty}\to\infty$.
If $x_{m,\infty}$ is bounded, then
$\delta_mr_m\ge\log d_m-O(1)$, so $\delta_m\ge2-o(1)$.
Together with $\delta_m\le\delta_{\max}$ and~\eqref{eq:base-scales} this gives
$\Omega(r_m)\asymp m$; also $\rho_m=O(d_m^{-1})$.
The claimed error follows from~\eqref{eq:base-parameters}.
If $x_{m,\infty}$ has a positive finite limit,
$\delta_mr_m=\log d_m-\log x_{m,\infty}\sim\log m$, which implies $\delta_m\to2$ and
then $\Omega(r_m)/d_m\to1$.
\end{proof}

\subsection{Inversion of the map \texorpdfstring{$n\mapsto x_{m,n}$}{n to x(m,n)}}
Fix $(m,d_m,\delta_m)$ and specialize the order map
$n(u)$ from~\eqref{eq:order-map} to $d=d_m$ and $\delta=\delta_m$.  By \eqref{eq:inverse-shift}, for $0\le x<x_{m,\infty}$ the saddle
displacement and the corresponding increment in derivative order are
\begin{align}
 s_m(x)&:=\frac1{\delta_m}
       \log\frac{1-\rho_m x/d_m}{1-x/x_{m,\infty}},\label{eq:scalar-shift}\\
 G_m(x)&:=n(r_m+s_m(x))-m,\label{eq:gap-inverse}
\end{align}
Thus $G_m$ is the increasing continuous inverse of
$\ell\mapsto x_{m,m+\ell}$ for real $\ell\ge0$, with
\[
 G_m(0)=0,\qquad \lim_{x\uparrow x_{m,\infty}}G_m(x)=\infty.
\]

To obtain a positive integer gap of the required parity, we round
$G_m(x)$ upward. Differentiating~\eqref{eq:relative-parameter}
in the later saddle point gives
\[
 \frac{\partial x_{m,n}}{\partial r_n}
 =\frac{d_m\delta_m\rho_n(1-\rho_m^2)}{(1-\rho_m\rho_n)^2}.
\]
By~\eqref{eq:order-derivative},
$n'(r_n)\ge2r_n\Omega(r_n)\ge d_m\delta_m r_n$.
Hence, uniformly for $n\ge m$,
\begin{equation}\label{eq:rounding}
 0<\frac{\partial x_{m,n}}{\partial n}
 \le C\frac{\rho_n}{r_n}\le C\frac{\rho_m}{r_m}=o(1).
\end{equation}
Thus rounding $G_m(x)$ upward to a positive integer of either prescribed
parity changes the corresponding value of $x_{m,n}$ by
$O(\rho_m/r_m)=o(\varepsilon_m)$, since $\rho_m\le\varepsilon_m$ and
$r_m\to\infty$.

Suppose $c>0$ is fixed, $0<\eta_m<c$, $\eta_m/\varepsilon_m\to\infty$,
and $x_{m,\infty}\ge c+\eta_m$. Round $G_m(c+\eta_m/2)$ upward to a
positive integer $g_m$ of either prescribed parity. By~\eqref{eq:rounding},
\[
 x_{m,m+g_m}=c+\frac{\eta_m}{2}+O(\rho_m/r_m)
           =c+\frac{\eta_m}{2}+o(\eta_m).
\]
Since the rounding is upward,
\[
 c+\frac{\eta_m}{2}\le x_{m,m+g_m}\le2c
\]
for all sufficiently large $m$.

\begin{lemma}[Asymptotics of the inverse map]\label{lem:inverse-scales}
If $x_{m,\infty}\to\infty$, then, uniformly for $x$ in fixed compact positive
intervals,
\begin{equation}\label{eq:inverse-infinite}
 G_m(x)=x\frac{r_m}{\rho_m}(1+o(1)).
\end{equation}
If $x_{m,\infty}\to x_\infty\in(0,\infty)$, then, locally uniformly for $0<x<x_\infty$,
\begin{equation}\label{eq:inverse-finite}
 \frac{G_m(x)}{d_mr_m}\longrightarrow\frac{x}{x_\infty-x}.
\end{equation}
\end{lemma}
\begin{proof}
In either case write $s:=s_m(x)$.  In the first case, the logarithm in
\eqref{eq:scalar-shift} gives
\[
 s_m(x)=\frac{x}{\delta_m x_{m,\infty}}(1+o(1))=o(1)
\]
by Lemma~\ref{lem:scales}.
Uniformly for $0\le t\le s_m(x)$, we have
$\Omega(r_m+t)/\Omega(r_m)=1+o(1)$ and $\delta_mt=o(1)$.
From~\eqref{eq:order-derivative} and
$\Omega(r_m)\sim d_m\delta_m/2$, uniformly on this interval,
\[
 n'(r_m+t)=d_m\delta_mr_m(1+o(1)).
\]
The term $n(r_m+t)/(r_m+t)$ is smaller than $2(r_m+t)\Omega(r_m+t)$
by a factor at most $O(r_m^{-1})$; the $\csch^2$ term is smaller by
$O_{\delta_{\max}}(e^{-2\delta_mr_m})$. Integrating from $t=0$ to
$t=s_m(x)$ proves~\eqref{eq:inverse-infinite}.

In the second case Lemma~\ref{lem:scales} gives $\delta_m\to2$ and
$\Omega(r_m)/d_m\to1$.  For $x$ in a compact subset of $(0,x_\infty)$,
\[
 s_m(x)\longrightarrow
 \tfrac12\log\frac{x_\infty}{x_\infty-x}.
\]
The exact order-map difference gives
\begin{align*}
 \frac{G_m(x)}{d_mr_m}
 ={}&\frac{\Omega(r_m)}{d_m}
       \left[\left(1+\frac{s}{r_m}\right)e^{2s}-1\right]
       -\frac{\alpha s}{d_mr_m}\\
 &-\frac{\delta_m}{2r_m}
       \left[(r_m+s)\coth(\delta_m(r_m+s))
                    -r_m\coth(\delta_mr_m)\right].
\end{align*}
The last line tends to zero since $s=O(1)$ and $\delta_mr_m\to\infty$.
The first line tends to
$x_\infty/(x_\infty-x)-1=x/(x_\infty-x)$.
Each estimate is uniform on the indicated compact $x$-sets.
\end{proof}

\subsection{The least odd gap for which strict interlacing fails}
\begin{proof}[Proof of Theorem~\ref{thm:capacity}]
The assertion for each individual polynomial is Proposition~\ref{prop:phase}.
Suppose first that $x_{m,\infty}\to\infty$ and fix $0<\eta<\pi/2$.
Every positive odd gap $\ell\le G_m(\pi/2-\eta)$ has
$x_{m,m+\ell}\le\pi/2-\eta$ and every member of the corresponding
pencil has exactly $d_m$ simple zeros on $\T$ for all sufficiently large
$m$.
Let $\widehat\ell_m$ be the smallest odd integer at least $G_m(\pi/2+\eta)$.
By upward rounding and~\eqref{eq:rounding},
\[
 \frac{\pi}{2}+\eta\le x_{m,m+\widehat\ell_m}=\frac{\pi}{2}+\eta+o(1).
\]
Proposition~\ref{prop:phase} therefore applies with margin $\eta$
and any fixed $X>\pi/2+\eta$. Thus
\begin{equation}\label{eq:first-bracket}
 G_m(\pi/2-\eta)<\ell_m^{\rm fail}
 \le G_m(\pi/2+\eta)+2
\end{equation}
for all sufficiently large $m$.
The two comparison gaps tend to infinity.
Divide by $r_m/\rho_m$, use~\eqref{eq:inverse-infinite}, and let
$\eta\downarrow0$ to obtain~\eqref{eq:infinite-capacity}.

For $x_{m,\infty}\to x_\infty>\pi/2$, choose additionally $\pi/2+\eta<x_\infty$.
The same bracket and~\eqref{eq:inverse-finite} give
\[
 \frac{\pi/2-\eta}{x_\infty-(\pi/2-\eta)}
 \le\liminf\frac{\ell_m^{\rm fail}}{d_mr_m}
 \le\limsup\frac{\ell_m^{\rm fail}}{d_mr_m}
 \le\frac{\pi/2+\eta}{x_\infty-(\pi/2+\eta)}.
\]
Sending $\eta$ to zero yields~\eqref{eq:finite-capacity}.
In both cases the odd gap used for the upper bound admits a pencil
member with a zero off $\T$ by Proposition~\ref{prop:phase}.
By Lemma~\ref{lem:inverse-scales}, its limiting ratio to the corresponding
asymptotic scale tends to $1$ as $\eta\downarrow0$. Choosing $\eta$ sufficiently
small for the given $\theta>0$ proves the asserted upper bounds.

For part~(3), the subcritical assertion is the last assertion of
Proposition~\ref{prop:phase}. In the supercritical case, apply the rounding
argument following~\eqref{eq:rounding} with $c=\pi/2$ and odd gaps, and then
apply Proposition~\ref{prop:phase} with margin $\eta_m/2$.
\end{proof}

These bounds locate the end of the initial interval of odd gaps for which
every member of the pencil has exactly $d_m$ simple zeros on $\T$.  They do
not assert that the same property is monotone after $\ell_m^{\rm fail}$.
Monotonicity of $x_{m,n}$ is sufficient for the lower bound; the upper bound
requires only one failing odd gap.

\subsection{Asymptotics of \texorpdfstring{$L_m^+$}{L+}}
\begin{proof}[Proof of Theorem~\ref{thm:filter-bandwidth}]
For parts~(1) and~(2), fix $0<\eta<\pi$, with $\pi+\eta<x_\infty$ in the finite-limit case.  By
Theorem~\ref{thm:filter-cone}, every $P_{m,A}$ involving only derivative
orders at most $m+G_m(\pi-\eta)$ has $d_m$ simple zeros on $\T$.
Let $\widehat L_m$ be the smallest positive even integer
at least $G_m(\pi+\eta)$. By upward rounding and~\eqref{eq:rounding},
\[
 \pi+\eta\le x_{m,m+\widehat L_m}=\pi+\eta+o(1).
\]
Theorem~\ref{thm:filter-cone}(3) therefore applies with margin $\eta$
and any fixed $X>\pi+\eta$, and the corresponding two-term combination
has at least four zeros off $\T$. Thus
\[
 G_m(\pi-\eta)<L_m^+\le G_m(\pi+\eta)+2.
\]
Applying Lemma~\ref{lem:inverse-scales} and then letting
$\eta\downarrow0$ gives the asymptotic formulas in parts~(1) and~(2).

For part~(3), if $x_{m,\infty}\le\pi-\eta_m$,
Theorem~\ref{thm:filter-cone}(2) gives $L_m^+=\infty$.
If instead $x_{m,\infty}$ is bounded and $x_{m,\infty}\ge\pi+\eta_m$,
apply the rounding argument following~\eqref{eq:rounding} with $c=\pi$ and
even gaps. Theorem~\ref{thm:filter-cone}(3), with margin $\eta_m/2$, supplies
a two-term combination with at least four zeros off $\T$.
\end{proof}

The upper bounds in the proofs of
Theorems~\ref{thm:capacity} and~\ref{thm:filter-bandwidth}
are obtained from combinations with zeros off $\mathbb T$.
Thus the first-failure asymptotics remain valid
if failure is required to include a zero off $\mathbb T$.
We make no assertion that the least failing orders
agree under the two definitions for fixed $m$.

\section{Fixed sampling spacing, equality cases, and examples}\label{sec:fixed}

For fixed $\delta>0$, we find the asymptotic behavior of $x_{m,\infty}$
from the saddle equation. We then apply the threshold theorems to prove
Theorem~\ref{thm:main}, treating the two equality cases separately.
We also verify the kernel hypotheses for the Riemann $\xi$-function and
the modified-Bessel family.

\subsection{Derivation of
\texorpdfstring{Theorem~\ref{thm:main}}{Theorem 1.1}}
Fix $\delta>0$ and $d_m/m\to\beta>0$.  The saddle equation gives
\[
 \Omega(r_m)\ge\frac{d_m\delta}{2},\qquad
 r_m\ge\frac12\log\frac{d_m\delta}{4\gamma}\longrightarrow\infty.
\]
Hence $\delta r_m\to\infty$, so the regime \eqref{eq:regime} holds with
$\delta_m\equiv\delta$.  Lemma~\ref{lem:scales} now gives
\begin{equation}\label{eq:fixed-center}
 r_m=\tfrac12\log\frac{d_m\delta}{4\gamma}+o(1),\qquad
 x_{m,\infty}\sim\left(\frac{4\gamma}{\delta}\right)^{\delta/2}
                   d_m^{1-\delta/2}.
\end{equation}
Therefore Theorems~\ref{thm:capacity} and~\ref{thm:filter-bandwidth} apply.

\begin{proof}[Derivation of Theorem~\ref{thm:main}, away from the equality cases]
If $0<\delta<2$, then $x_{m,\infty}\to\infty$.
Theorem~\ref{thm:capacity} gives
$\ell_m^{\rm fail}\sim(\pi/2)r_me^{\delta r_m}$. Substituting
\eqref{eq:fixed-center} and using $d_m\sim\beta m$ gives the formula
in Theorem~\ref{thm:main}(1).

At $\delta=2$, $x_{m,\infty}\to2\gamma$.  If $\gamma>\pi/4$, the finite-limit
law gives
$\ell_m^{\rm fail}\sim\pi d_mr_m/(4\gamma-\pi)$.

If $\delta>2$, $x_{m,\infty}$ tends to zero.
If $\delta=2$ and $\gamma<\pi/4$, it tends to a value below $\pi/2$.
In both cases Theorem~\ref{thm:capacity} gives
$\ell_m^{\rm fail}=\infty$ eventually.

For compatibility under nonnegative linear combinations,
Theorem~\ref{thm:filter-bandwidth} and
\eqref{eq:fixed-center} give
\[
 L_m^+\sim\pi r_me^{\delta r_m}\quad(0<\delta<2),
 \qquad
 L_m^+\sim\frac{\pi}{2\gamma-\pi}d_mr_m
 \quad(\delta=2,\ \gamma>\pi/2).
\]
If $\delta>2$, or if $\delta=2$ and $\gamma<\pi/2$, then
$L_m^+=\infty$ eventually.  The equality $\gamma=\pi/2$ is treated below.
The assertion for all individual polynomials $P_{d_m,n,\delta}[F]$,
with integer $n\ge m$, follows from Proposition~\ref{prop:phase}(1).
\end{proof}

The inverse estimates also give pointwise limits for prescribed sequences
of positive odd gaps $\ell_m$.

For $0<\delta<2$, \eqref{eq:inverse-infinite} and monotonicity give
\[
 \frac{\ell_m}{r_m/\rho_m}\to x\in(0,\infty)
 \quad\Longrightarrow\quad x_{m,m+\ell_m}\to x.
\]
Indeed, for $0<\epsilon<x$, sandwich $\ell_m$ between
$G_m(x-\epsilon)$ and $G_m(x+\epsilon)$, and let $\epsilon\downarrow0$.
Proposition~\ref{prop:phase} gives simple unit-circle zeros for every pencil
member if $x<\pi/2$. If $x>\pi/2$, it gives a finite real $U$ for which
the corresponding pencil member has a zero off the unit circle.
The conclusion below $\pi/2$ is uniform when the normalized gaps are
bounded by any fixed number less than $\pi/2$.

For $\delta=2$, \eqref{eq:inverse-finite} similarly gives
\begin{equation}\label{eq:fixed-two-phase}
 \frac{\ell_m}{d_mr_m}\to a\in(0,\infty)
 \quad\Longrightarrow\quad x_{m,m+\ell_m}\to\frac{2\gamma a}{1+a}.
\end{equation}
For $\gamma>\pi/4$, Proposition~\ref{prop:phase} therefore gives simple
unit-circle zeros for every pencil member when $a<\pi/(4\gamma-\pi)$.
When $a>\pi/(4\gamma-\pi)$, it gives a finite real $U$ for which
the corresponding pencil member has a zero off the unit circle.

\subsection{The equality cases at spacing two}
At $\delta=2$, let $c=2\gamma\in\{\pi/2,\pi\}$.
The saddle-point equation gives
\[
 \Omega(r_m)=\frac{m}{r_m}+\alpha+d_m\coth(2r_m),
 \qquad e^{-2r_m}=\frac{c}{\Omega(r_m)}.
\]
Hence
\begin{equation}\label{eq:equality-capacity}
 x_{m,\infty}=\frac{c}{\coth(2r_m)+m/(d_mr_m)+\alpha/d_m}<c.
\end{equation}
Since $d_m/m\to\beta$, $r_m\sim\frac12\log m$, and
$\coth(2r_m)-1=O(e^{-4r_m})$, we have
\begin{equation}\label{eq:equality-deficit}
 c-x_{m,\infty}\sim\frac{c}{\beta r_m}.
\end{equation}
Since $x_{m,\infty}<c$, Lemma~\ref{lem:scales} gives
$\varepsilon_m=O(m^{-1/2})$.
With $\eta_m=(c-x_{m,\infty})/2$, equation~\eqref{eq:equality-deficit} gives
\[
 \frac{\eta_m}{\varepsilon_m}\longrightarrow\infty.
\]

If $c=\pi/2$, Proposition~\ref{prop:phase} gives
$\ell_m^{\rm fail}=\infty$ eventually.
If $c=\pi$, Theorem~\ref{thm:filter-cone}(2) gives, for all sufficiently
large $m$, $d_m$ simple unit-circle zeros for every nonzero nonnegative
combination of sampling polynomials with derivative orders $n\ge m$ of
one parity. In particular, $L_m^+=\infty$ for all sufficiently large $m$.

\subsection{The Riemann \texorpdfstring{$\xi$}{xi}-function}
\enlargethispage{3\baselineskip}
Let $\zeta(s)$ denote the Riemann zeta function and
$\xi(s)=\tfrac12s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s)$ the Riemann $\xi$-function. For $u\mapsto8\xi(1/2+u)$, the theta-kernel representation in the
normalization used here is
\begin{equation}\label{eq:riemann-kernel}
 \begin{split}
 8\xi(1/2+u)&=32\int_0^\infty \mathcal K_\xi(t)\cosh(ut)\dd,\\
 \mathcal K_\xi(t)&=\sum_{j\ge1}
  (2\pi^2j^4e^{9t/2}-3\pi j^2e^{5t/2})e^{-\pi j^2e^{2t}}.
 \end{split}
\end{equation}
With the present normalization of the kernel, the Fourier integral
representation in Lagarias--Montague~\cite[(1.2)]{LagariasMontague2011} reads
\[
 \xi(1/2+iz)=4\int_0^\infty\mathcal K_\xi(t)\cos(zt)\dd.
\]
Substitution of $z=-iu$ and multiplication by $8$ give
\eqref{eq:riemann-kernel}.

Every summand of $\mathcal K_\xi$ is positive for real $t\ge0$.
Factor the kernel as
\begin{equation}\label{eq:riemann-factor}
 \begin{split}
 \mathcal K_\xi(t)&=2\pi^2e^{(9/2)t-\pi e^{2t}}h_\xi(t),\\
 h_\xi(t)&:=\sum_{j\ge1}
 \left(j^4-\frac{3j^2}{2\pi}e^{-2t}\right)
                    e^{-\pi(j^2-1)e^{2t}}.
 \end{split}
\end{equation}
For real $t>0$, the $j=1$ term and the termwise upper bound
$j^4e^{-\pi(j^2-1)}$ give
\[
 0<1-\frac{3}{2\pi}\le h_\xi(t)
 \le\sum_{j\ge1}j^4e^{-\pi(j^2-1)}<\infty.
\]
These bounds verify the real upper and lower bounds in
Definition~\ref{def:kernel}.

The series is locally normally convergent for
$\Re t>0$, $|\Im t|<\pi/4$, since $\Re e^{2t}>0$ on each compact
subset.  Write $t=u+y$ on a fixed rectangle from Definition~\ref{def:kernel},
with $|\Re y|\le H$ and $|\Im y|\le\pi/4-\eta$. Then
\[
 \Re e^{2(u+y)}\ge e^{2u-2H}\sin(2\eta)>0.
\]
The $j=1$ correction is $O_{H,\eta}(e^{-2u})$, and this lower bound
makes the sum over $j\ge2$ equal to
$O_{H,\eta}(\exp(-c_{H,\eta}e^{2u}))$ for some $c_{H,\eta}>0$.
Thus $h_\xi$ satisfies~\eqref{eq:amplitude}.
The Riemann kernel therefore satisfies Definition~\ref{def:kernel} with
\[
 c_0=2\pi^2,\qquad\alpha=9/2,\qquad\gamma=\pi.
\]
Substitution in Theorem~\ref{thm:main} gives the explicit constants and the asserted eventual unit-circle zero conclusions.  At spacing two,
\[
 \ell_m^{\rm fail}\sim\frac13d_mr_m\sim\frac{\beta}{6}m\log m,
 \qquad L_m^+\sim d_mr_m\sim\frac{\beta}{2}m\log m.
\]
These conclusions concern the sampling
polynomials built from $\xi$; they make no assertion
about the zeros of $\zeta(s)$.

\subsection{The modified-Bessel family}
The following nonarithmetic family satisfies Definition~\ref{def:kernel}
for every $\gamma>0$.  At $\delta=2$, it gives examples on both sides
of $\gamma=\pi/4$ and $\gamma=\pi/2$.  Here $K_\nu$ is the modified Bessel function of the second kind, $u$ is
twice its order, and the argument $2\gamma$ remains fixed.
For every fixed $\gamma>0$, we have
\begin{equation}\label{eq:bessel-source}
 16K_{u/2}(2\gamma)=32\int_0^\infty
 e^{-2\gamma\cosh(2t)}\cosh(ut)\dd.
\end{equation}
The last equality follows from the standard formula
$K_\nu(x)=\int_0^\infty e^{-x\cosh y}\cosh(\nu y)\,\mathrm dy$
after the change of variable $y=2t$; see~\cite[10.32.9]{DLMFBesselK}.
Here
\[
 e^{-2\gamma\cosh(2t)}=e^{-\gamma e^{2t}}h_\gamma(t),
 \qquad h_\gamma(t):=e^{-\gamma e^{-2t}}.
\]
The amplitude is entire, satisfies $e^{-\gamma}\le h_\gamma(t)\le1$
for $t>0$, and obeys~\eqref{eq:amplitude} on every fixed rectangle.
Thus Definition~\ref{def:kernel} applies with $c_0=1$ and $\alpha=0$.
Theorem~\ref{thm:main} gives the fixed-spacing conclusions, with derivatives
taken with respect to $u$ at fixed Bessel argument $2\gamma$.

\section{Linear combinations of derivative period polynomials}\label{sec:arithmetic-application}

For derivative period polynomials, we use
\cite[Propositions~3.6--3.7]{JinOddPeriod2026} in place of the fixed-kernel
estimate of Theorem~\ref{thm:response}. We first derive the normalization
and state the required uniform estimate in Lemma~\ref{lem:arithmetic-edge}.
The polynomial lemmas of Sections~\ref{sec:finite}
and~\ref{sec:thresholds} then prove Theorem~\ref{thm:arithmetic-cone}.
No positivity assumption on $f(iy)$ for $y>0$ is used.
Throughout this section all eigenforms have weight $k$. In subscripts
that include an eigenform, we omit its weight.

\subsection{Arithmetic normalization and exponential approximation}
The defining right-hand side in~\eqref{eq:arithmetic-saddle} is strictly
increasing because
\[
 \frac{d}{d\phi}\left\{(k-1)\frac{\phi}{2\pi-\phi}
 \log\frac{k-1}{2\pi-\phi}\right\}
 =\frac{k-1}{(2\pi-\phi)^2}
 \left\{2\pi\log\frac{k-1}{2\pi-\phi}+\phi\right\}>0.
\]
Thus $\phi_{k,\mu}$ is uniquely defined and increases with $\mu$.

Put $d:=k-2$.  For a normalized level-one Hecke eigenform $f$, the Hecke
eigenvalues are real, and the completed $L$-function satisfies
\[
 \Lambda_f(s)=(-1)^{k/2}\Lambda_f(k-s).
\]
At derivative order zero, \eqref{eq:arithmetic-Q} agrees with the integral
normalization used by Craig--Raji:
\[
 Q_{f,0}(z)=\int_0^{i\infty}f(\tau)(\tau-z)^{k-2}\,d\tau.
\]
Indeed, expansion of the integral and
$\int_0^{i\infty}f(\tau)\tau^j\,d\tau=i^{j+1}\Lambda_f(j+1)$
give \eqref{eq:arithmetic-Q} with $\mu=0$, because $k-2$ is even and
$(-1)^ji^{j+1}=i^{1-j}$.

For integers $\mu\ge0$ and $r\in\{0,\ldots,d\}$, define
\[
 c_{f,\mu}(r)
 :=\frac{(2\pi)^{k-1}}{r!(d-r)!}\Lambda_f^{(\mu)}(k-1-r).
\]
The coefficients are real.  Differentiating the functional equation gives,
with $\sigma_{k,\mu}:=(-1)^{k/2+\mu}$,
\[
 \Lambda_f^{(\mu)}(s)
 =\sigma_{k,\mu}\Lambda_f^{(\mu)}(k-s),
 \qquad
 c_{f,\mu}(d-r)=\sigma_{k,\mu}c_{f,\mu}(r).
\]
At the central index, $c_{f,\mu}(d/2)=0$ when
$\sigma_{k,\mu}=-1$.  When $\sigma_{k,\mu}=1$, the two terms in
\eqref{eq:arithmetic-completion} contain the central coefficient twice; this
explains the factor $1/2$ in the definition
\begin{equation}\label{eq:arithmetic-edge}
 q_{f,\mu}(w):=\sum_{r=0}^{d/2-1}c_{f,\mu}(r)w^r
       +\frac12c_{f,\mu}(d/2)w^{d/2}.
\end{equation}
Reindexing~\eqref{eq:arithmetic-Q} by $j=d-r$ gives
\begin{equation}\label{eq:arithmetic-completion}
 Q_{f,\mu}(z)=i^{1-d}d!(2\pi)^{-d-1}
 \left\{q_{f,\mu}(iz)+\sigma_{k,\mu}q_{f,\mu}^*(iz)\right\},
\end{equation}
where reversal is taken with respect to the prescribed degree $d$.  Thus the
rotation, reversal degree, and nonzero scalar are common to all forms and
derivative orders of weight $k$.

\begin{lemma}[Uniform exponential approximation]\label{lem:arithmetic-edge}
Fix $R>1$.  For all sufficiently large even $k$, uniformly in all integers
$\mu\ge0$ and normalized level-one Hecke eigenforms $f\in S_k(\mathrm{SL}_2(\mathbb Z))$,
\[
 q_{f,\mu}(0)>0.
\]
The polynomial
\[
 J_{f,\mu}(w):=\frac{q_{f,\mu}(w)}{q_{f,\mu}(0)}
\]
satisfies $J_{f,\mu}(0)=1$, is zero-free on $|w|\le R$, and, for the branch
of the logarithm vanishing at $w=0$,
\begin{equation}\label{eq:arithmetic-log-edge}
 \sup_{|w|\le R}
 \left|\log J_{f,\mu}(w)-(2\pi-\phi_{k,\mu})w\right|
 \le \frac{C_R}{k},
\end{equation}
where $C_R$ depends only on the fixed radius.
\end{lemma}

\begin{proof}
The coefficient and central-term definitions agree with
\cite[(2.2) and (2.6)]{JinOddPeriod2026}, with its derivative index $m$
replaced by $\mu$.
Indeed, since $d=k-2$ and $\Gamma(k-1-r)=(d-r)!$,
\[
 \frac{\Lambda_f^{(\mu)}(k-1-r)}
 {(2\pi)^{-(k-1-r)}\Gamma(k-1-r)}
 \frac{(2\pi)^r}{r!}
 =c_{f,\mu}(r).
\]
The factor $1/2$ at $r=d/2$ is the same in both definitions.

We first prove that $q_{f,\mu}(0)>0$. Equation~(3.33) in
\cite{JinOddPeriod2026}, proved within Proposition~3.6, gives, uniformly
in $\mu$ and $f$,
\[
 \Lambda_f^{(\mu)}(k-1)
 =\left\{\int_1^\infty e^{-2\pi y}y^{k-1}(\log y)^\mu\,\frac{dy}{y}\right\}
 (1+o(1)).
\]
Since
\[
 q_{f,\mu}(0)=\frac{(2\pi)^{k-1}}{(k-2)!}
 \Lambda_f^{(\mu)}(k-1),
\]
it follows that $q_{f,\mu}(0)>0$ for all sufficiently large $k$,
uniformly in $f$ and $\mu$.

The estimate in \cite[Proposition~3.7]{JinOddPeriod2026} is stated on every
fixed disk and is uniform in the integer derivative order and the normalized
level-one Hecke eigenform. The exponential rate in that proposition is
$a=(k-1)e^{-x_0}$, where $x_0>0$ satisfies
\[
 2\pi e^{x_0}=k-1+\mu/x_0.
\]
Hence
\[
 \mu=(k-1)\frac{2\pi-a}{a}\log\frac{k-1}{a}.
\]
Since $0<a\le2\pi$, \eqref{eq:arithmetic-saddle} gives
$a=2\pi-\phi_{k,\mu}$.
Thus \cite[Proposition~3.7, equation~(3.36)]{JinOddPeriod2026} gives, for
every fixed $R>0$,
\begin{equation}\label{eq:quoted-edge}
 \sup_{|w|\le R}
 \left|J_{f,\mu}(w)-e^{(2\pi-\phi_{k,\mu})w}\right|
 \le\frac{C_R}{k}
\end{equation}
uniformly in $\mu$ and $f$. On $|w|\le R$ the model exponential has modulus
at least $e^{-2\pi R}$. For all sufficiently large $k$,
\eqref{eq:quoted-edge} therefore gives
\[
 |J_{f,\mu}(w)|\ge e^{-2\pi R}-C_R/k>0
 \qquad (|w|\le R).
\]
Write
\[
 J_{f,\mu}(w)e^{-(2\pi-\phi_{k,\mu})w}=1+e(w),
  \qquad \sup_{|w|\le R}|e(w)|\le C_R/k,
 \qquad e(0)=0.
\]
For large $k$ the power-series branch $\log(1+e)$ is analytic on the fixed
disk and has norm $O_R(k^{-1})$, which proves
\eqref{eq:arithmetic-log-edge}.
\end{proof}

\subsection{Proof of the compatibility and pencil theorem}
\begin{proof}[Proof of Theorem~\ref{thm:arithmetic-cone}]
Fix $R_\ast>1$. For any two normalized eigenforms $f,g$ and derivative
orders $\mu,\nu$, Lemma~\ref{lem:arithmetic-edge} gives
\begin{equation}\label{eq:arithmetic-ratio}
 \begin{aligned}
 &\sup_{|w|\le R_\ast}
 \left|\log\frac{J_{g,\nu}(w)}{J_{f,\mu}(w)}
       +(\phi_{k,\nu}-\phi_{k,\mu})w\right|
 \le\frac{2C_{R_\ast}}{k},\\
 &\sup_{|w|\le R_\ast}\left|
 \frac{J_{g,\nu}(w)}{J_{f,\mu}(w)}
 -e^{-(\phi_{k,\nu}-\phi_{k,\mu})w}\right|
 =O_{R_\ast}(k^{-1}).
 \end{aligned}
\end{equation}
Here the logarithm is normalized to vanish at zero. The second estimate
follows by exponentiating the first, since
$|\phi_{k,\nu}-\phi_{k,\mu}|<2\pi$.

\smallskip\noindent\emph{Part~(1).}
Write $J_j:=J_{f_j,\mu_j}$ and $q_j:=q_{f_j,\mu_j}$.
Relabel the summands so that $\phi_{k,\mu_1}=\min_j\phi_{k,\mu_j}$.
Then
\[
 \Delta_j:=\phi_{k,\mu_j}-\phi_{k,\mu_1}\in[0,\pi-\omega].
\]
For the nonnegative combination in part~(1), put
\[
 q:=\sum_j b_jq_j=\sum_j b_jq_j(0)J_j.
\]
The coefficients in the second sum are nonnegative and not all zero,
because $q_j(0)>0$. With the first estimate in \eqref{eq:arithmetic-ratio} and the
zero-freeness from Lemma~\ref{lem:arithmetic-edge}, apply Lemma~\ref{lem:positive-sector}
with reference polynomial $J_1$, parameters $x_j=\Delta_j$, and
$e_{\mathrm{loc}}=2C_{R_\ast}/k$.
For all sufficiently large $k$, $2C_{R_\ast}/k<\omega/2$, so the lemma
shows that $q$ is zero-free on $\overline\D$. The lower bound on $k$
is independent of the number of summands and of their coefficients.
Since all $\mu_j$ have the same parity, the signs $\sigma_{k,\mu_j}$
agree; write their common value as $\sigma$. Linearity of reversal and
\eqref{eq:arithmetic-completion} give
\[
 \sum_j b_jQ_{f_j,\mu_j}(z)
 =i^{1-d}d!(2\pi)^{-d-1}\{q(iz)+\sigma q^*(iz)\}.
\]
Here the reversal degree is $d=k-2$, and
$q+\sigma q^*=\sigma(q^*+\sigma q)$.
Lemma~\ref{lem:positive-sector} therefore gives exactly $d$ simple
zeros on $\mathbb T$.

\smallskip\noindent\emph{Part~(2).}
Put
\[
 J_0:=J_{f,\mu},\qquad J_1:=J_{g,\nu},\qquad
 \Delta:=\phi_{k,\nu}-\phi_{k,\mu}.
\]
Choose $c:=q_{f,\mu}(0)/q_{g,\nu}(0)>0$, and put
$\sigma:=\sigma_{k,\mu}=\sigma_{k,\nu}$.  By~\eqref{eq:arithmetic-completion},
$Q_{f,\mu}(-iw)+cQ_{g,\nu}(-iw)$ is a nonzero scalar multiple of
$S+\sigma S^*$, where $S=J_0+J_1$.

By Lemma~\ref{lem:arithmetic-edge}, $J_0$ and $J_1$ are zero-free on
$|w|\le R_\ast$, and the second estimate in \eqref{eq:arithmetic-ratio}
gives the required approximation.
Since $\pi+\omega\le\Delta<2\pi$, apply Lemma~\ref{lem:same-parity-unstable}
with $d=k-2$, $x=\Delta$, $X=2\pi$, and $\eta=\min\{\omega,\pi/2\}$.
Its rate condition holds since $\eta$ is fixed.

The rotation $z=-iw$ gives at least four zeros of
$Q_{f,\mu}+cQ_{g,\nu}$ off the unit circle.
Applying~\eqref{eq:blaschke}--\eqref{eq:poisson-derivative}
separately to $J_0$ and $J_1$, and then using~\eqref{eq:arithmetic-completion},
shows that each summand has $k-2$ simple zeros on the unit circle.

\smallskip\noindent\emph{Part~(3).}
Now let $\mu<\nu$ have opposite parity and put
\[
 J_0:=J_{f,\mu},\qquad J_1:=J_{g,\nu},\qquad
 \Delta:=\phi_{k,\nu}-\phi_{k,\mu}.
\]

Put $\sigma:=\sigma_{k,\mu}$, so that $\sigma_{k,\nu}=-\sigma$.
For finite $U$, substitute $z=-iw$ in~\eqref{eq:arithmetic-completion},
divide the pencil by
\[
 i^{1-d}d!(2\pi)^{-d-1}q_{f,\mu}(0),
\]
and multiply by $\sigma$. We obtain
\[
 (J_0^*+\sigma J_0)+i\tau(J_1^*-\sigma J_1),
 \qquad \tau=-U\frac{q_{g,\nu}(0)}{q_{f,\mu}(0)}.
\]
The parameter ranges over $\mathbb R$, with $U=\infty$ corresponding to
$\tau=\infty$.

\smallskip\noindent\emph{Case $\Delta\le\pi/2-\omega$.}
If $\Delta\le\pi/2-\omega$, then, for $|w|\le1$,
\[
 \Re e^{-\Delta w}\ge e^{-\pi/2}\sin\omega>0.
\]
By Lemma~\ref{lem:arithmetic-edge}, $J_0$ is zero-free on $\overline\D$.
The second estimate in \eqref{eq:arithmetic-ratio} gives
\[
 \Re\frac{J_1(w)}{J_0(w)}>0 \qquad (|w|\le1)
\]
for all sufficiently large $k$. Lemma~\ref{lem:stable} therefore proves
the first assertion in part~(3).

\smallskip\noindent\emph{Case $\Delta\ge\pi/2+\omega$.}
The polynomials $J_0$ and $J_1$ are zero-free on $|w|\le R_\ast$ by
Lemma~\ref{lem:arithmetic-edge}. Since $\Delta-\pi/2\ge\omega>0$,
the error in the second estimate in \eqref{eq:arithmetic-ratio} is
$o(\Delta-\pi/2)$ uniformly. Condition~\eqref{eq:shrinking-contour-rate}
holds because $d=k-2\to\infty$ and $\Delta-\pi/2\ge\omega$.
Since $\Delta<2\pi$,
Lemma~\ref{lem:unstable}, with $x_m=\Delta$ and $X=2\pi$, shows that
$J_0^*+\sigma J_0+i(J_1^*-\sigma J_1)$ has a zero in $\D$.
By the parameter relation above, this corresponds to
\[
 U=-\frac{q_{f,\mu}(0)}{q_{g,\nu}(0)},
\]
which is finite. Under $z=-iw$, the zero just obtained gives a zero of
$Q_{f,\mu}+iUQ_{g,\nu}$ in $\D$, by~\eqref{eq:arithmetic-completion}.

\smallskip\noindent\emph{Asymptotics of the least orders.}
It remains to prove the asymptotic formulas for $L_{f,k}^+$ and
$\ell_{f,k}^{\mathrm{fail}}$. Setting $\phi=\pi$ and $\phi=\pi/2$ in
\eqref{eq:arithmetic-saddle} gives, respectively, the following real values
of $\mu$:
\[
 (k-1)\log\frac{k-1}{\pi}\quad(\phi=\pi),
 \qquad
 \frac{k-1}{3}\log\frac{2(k-1)}{3\pi}\quad(\phi=\pi/2).
\]
For the orders considered below, $\mu=O((k-1)\log(k-1))$. Since
$\log((k-1)/(2\pi-\phi_{k,\mu}))\ge\log((k-1)/(2\pi))$,
equation~\eqref{eq:arithmetic-saddle} gives
$\phi_{k,\mu}/(2\pi-\phi_{k,\mu})=O(1)$. Thus these parameters remain in a
fixed compact subset of $[0,2\pi)$. Dividing~\eqref{eq:arithmetic-saddle}
by $(k-1)\log(k-1)$ now gives, uniformly on each such compact set,
\begin{equation}\label{eq:arithmetic-inversion}
 \frac{\mu}{(k-1)\log(k-1)}
 =\frac{\phi_{k,\mu}}{2\pi-\phi_{k,\mu}}
  +O((\log(k-1))^{-1}).
\end{equation}
Fix $0<\theta<1$.  Choose even integers within $O(1)$ of
\[
 (1\pm\theta)(k-1)\log\frac{k-1}{\pi}.
\]
The corresponding values of $\phi_{k,\mu}$ tend respectively to
\[
 \frac{2\pi(1\pm\theta)}{2\pm\theta},
\]
which lie a fixed positive distance on opposite sides of $\pi$.  Likewise,
choose odd integers within $O(1)$ of
\[
 (1\pm\theta)\frac{k-1}{3}\log\frac{2(k-1)}{3\pi}.
\]
The corresponding values of $\phi_{k,\mu}$ tend to
\[
 \frac{2\pi(1\pm\theta)}{4\pm\theta},
\]
which lie on opposite sides of $\pi/2$.  The $O(1)$ parity rounding does not
change a scale of order $(k-1)\log(k-1)$. Since $\phi_{k,0}=0$, monotonicity
and part~(1) show that every nonzero nonnegative combination of the polynomials
$Q_{f,\mu}$ over even orders up to the chosen lower even order has $k-2$
simple zeros on the unit circle. Part~(2), applied with $g=f$, $\mu=0$,
and $\nu$ equal to the chosen upper even order, gives a positive two-term
combination with zeros off the unit circle.
Part~(3) gives simple unit-circle zeros for every pencil member at each odd
order up to the chosen lower odd order, and a pencil member with a zero off
the unit circle at the chosen upper odd order.  First let $k\to\infty$ and then $\theta\downarrow0$.
The upper and lower bounds for each least failing order give
\eqref{eq:arithmetic-first-failure}.  The monotonicity invoked here is that of $\mu\mapsto\phi_{k,\mu}$.
Each upper bound requires only one admissible combination with a zero
off the unit circle.  For each fixed $\theta$, the lower bounds on $k$
used above are independent of $f$, so both asymptotic formulas hold
uniformly in $f$.
\end{proof}

\subsection{First-failure scales and consequences}
\begin{corollary}[A concrete derivative-order range]\label{cor:arithmetic-concrete}
Fix $0<\theta<1$.  For all sufficiently large even $k$ with
$S_k(\mathrm{SL}_2(\mathbb Z))\ne\{0\}$, the following hold.
\begin{enumerate}
\item If $f_1,\ldots,f_N$ are normalized level-one Hecke eigenforms and the $\mu_j$ are even
integers satisfying
\[
 0\le \mu_j\le
 (1-\theta)(k-1)\log\frac{k-1}{\pi},
\]
then every nonzero combination $\sum_j b_jQ_{f_j,\mu_j}$ with $b_j\ge0$
has exactly $k-2$ simple zeros on the unit circle.
\item For any normalized level-one Hecke eigenforms $f,g$, there is an even integer $\nu$
with
\[
 \nu=(1+\theta)(k-1)\log\frac{k-1}{\pi}+O(1)
\]
and a coefficient $c>0$ such that $Q_{f,0}+cQ_{g,\nu}$ has at least four zeros
away from the unit circle.
\end{enumerate}
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:arithmetic-concrete}]
By~\eqref{eq:arithmetic-inversion} and the even-order limits established
in the proof of Theorem~\ref{thm:arithmetic-cone}, the parameters at the two
real orders $(1\pm\theta)(k-1)\log((k-1)/\pi)$ tend respectively to limits
strictly below and above $\pi$. Choose a fixed $\omega>0$ smaller than both
limiting distances from $\pi$. Monotonicity and
Theorem~\ref{thm:arithmetic-cone}(1) give the first assertion.
Choose $\nu$ to be an even integer within $O(1)$ of the upper real order;
as in that proof, this rounding leaves the parameter limit unchanged.
Theorem~\ref{thm:arithmetic-cone}(2) gives the second assertion.
\end{proof}

The next corollary treats a lower bound $\mu_0$ on the derivative orders,
rather than an upper bound measured from order zero.
\enlargethispage{2\baselineskip}

\begin{corollary}[Compatibility for all later derivative orders of one parity]\label{cor:arithmetic-tail}
Fix $0<\omega<\pi/2$.  For all sufficiently large even $k$ with
$S_k(\mathrm{SL}_2(\mathbb Z))\ne\{0\}$, let $\mu_0\ge0$ be an integer.
If $\phi_{k,\mu_0}\ge\pi+\omega$, then every nonzero finite nonnegative
combination of polynomials $Q_{f_j,\mu_j}$, where the $f_j$ are normalized level-one Hecke eigenforms,
$\mu_j\ge\mu_0$, and $\mu_j\equiv\mu_0\pmod2$, has exactly
$k-2$ simple zeros on the unit circle.  If instead
$\phi_{k,\mu_0}\le\pi-\omega$, then for any normalized level-one Hecke eigenforms $f,g$
there are an integer $\nu>\mu_0$ with $\nu\equiv\mu_0\pmod2$ and a coefficient
$c>0$ such that $Q_{f,\mu_0}+cQ_{g,\nu}$ has at least four zeros off the unit
circle.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:arithmetic-tail}]
The number $\phi_{k,\mu}$ is strictly increasing in $\mu$ and tends to
$2\pi$.  If $\phi_{k,\mu_0}\ge\pi+\omega$, then every
$\phi_{k,\mu}$ with $\mu\ge\mu_0$ and
$\mu\equiv\mu_0\pmod2$ lies in $[\phi_{k,\mu_0},2\pi)$, an interval of
length at most $\pi-\omega$.  Part~(1) of Theorem~\ref{thm:arithmetic-cone} gives the first
assertion.  If $\phi_{k,\mu_0}\le\pi-\omega$, choose
$\nu>\mu_0$ of the same parity so large that
$\phi_{k,\nu}>2\pi-\omega/2$.  Then
\[
 \phi_{k,\nu}-\phi_{k,\mu_0}>\pi+\omega/2,
\]
and Theorem~\ref{thm:arithmetic-cone}(2), applied with the fixed parameter
$\omega/2$, gives the asserted two-term combination with zeros off the unit
circle.
\end{proof}

\begin{remark}\label{rem:arithmetic-scope}
Theorem~\ref{thm:arithmetic-cone} assumes a fixed $\omega>0$.  It does not
treat sequences $\omega=\omega_k\to0$ or the exact finite-$k$ endpoints.  The
derivative-order scale $(k-1)\log((k-1)/\pi)$ in
\eqref{eq:arithmetic-first-failure} also occurs in the odd-part transition
proved in \cite{JinOddPeriod2026}. The new results here concern combinations
of the full polynomials at different derivative orders.

For the common-order consequence in Section~\ref{sec:intro-arithmetic},
let $g=\sum_j b_jf_j$ be as there. After
rescaling $g$, we may assume $\sum_j b_j=1$.  Deligne's bound for the
Fourier coefficients then gives
$|L_g(s)-1|\le\zeta(3)^2-1<1$ for $\Re s\ge k/2+5/2$.
Put $d=k-2$ and $F_g(u):=\Lambda_g(k/2+u)$.
The functional equation therefore places all zeros of $F_g$ in
$|\Re u|\le5/2$. This entire function has order at most one, and
$5/2<\sqrt{k-2}/2$ for all sufficiently large $k$.
The functional equation and the reality of its Taylor coefficients give
\[
 F_g(-\bar u)=(-1)^{k/2}\overline{F_g(u)}.
\]
As $s\to+\infty$ on the real axis, $L_g(s)\to1$ and
$L_g^{(q)}(s)\to0$ for every fixed integer $q\ge1$.
For each fixed integer $\mu\ge0$, the gamma-growth argument in the proof
of \cite[Lemma~5.4]{JinSharpSampling2026} gives
\[
 \frac{F_g^{(\mu)}(u+j-d/2)}{F_g^{(\mu)}(u+d/2)}
 =O(u^{j-d}),\qquad 0\le j<d,
\]
as $u\to+\infty$ along the real axis. Consequently, for every $\zeta\in\T$,
\[
 \frac{\displaystyle\sum_{j=0}^d\binom dj\zeta^j
 F_g^{(\mu)}(u+j-d/2)}
 {F_g^{(\mu)}(u+d/2)}
 \longrightarrow\zeta^d\ne0.
\]
Thus \cite[Theorem~1.2]{JinSharpSampling2026} gives $d$ simple zeros on
the unit circle for $P_{d,\mu,1}[F_g]$ for all sufficiently large $k$.
The identity
\[
 Q_{g,\mu}(z)=iz^dP_{d,\mu,1}[F_g](1/(iz))
\]
transfers this conclusion to $Q_{g,\mu}$.
\end{remark}

\section{Conclusion}\label{sec:conclusion}

For fixed kernels, the general results do not resolve
\[
 |x_{m,\infty}-\pi/2|=O(\varepsilon_m)
 \quad\text{or}\quad
 |x_{m,\infty}-\pi|=O(\varepsilon_m).
\]
The equality cases in Theorem~\ref{thm:main} are resolved because their
deficits are asymptotically larger than $\varepsilon_m$.

The arithmetic theorem treats fixed positive margins. Shrinking margins
and exact finite-weight endpoints are not treated here. In particular,
the $O(k^{-1})$ threshold neighborhoods are at the scale of the error in
Lemma~\ref{lem:arithmetic-edge}.

Further questions are whether Theorem~\ref{thm:arithmetic-cone} extends
to higher level and whether combinations of derivative period polynomials
of different orders admit an arithmetic interpretation.

\section*{Declaration of AI Use}

During the preparation of this manuscript, the author used
OpenAI ChatGPT to assist with language editing, symbolic
consistency checks, and the review and organization of
mathematical arguments.
The author independently verified the mathematical statements,
proofs, computations, and references, reviewed and edited the
AI-assisted output, and takes full responsibility for the
final manuscript.

\section*{Acknowledgments}

The author was supported by the National Research Foundation
of Korea (NRF) grant funded by the Korea government (MSIT)
(No.~RS-2026-25601245).

\appendix
\section{Uniform saddle-point estimates}\label{app:saddle}

This appendix proves Lemma~\ref{lem:local} and
Propositions~\ref{prop:packet} and~\ref{prop:transport}. We locate the
critical point of $\Phi_u$ and estimate $J_{n(u)}^{[u]}$. We then use
\eqref{eq:J-transport} to estimate
$\log(J_n^{[r_m]}/J_m^{[r_m]})$. All notation introduced below is local to
these proofs.

\begin{proof}[Proof of Lemma~\ref{lem:local}]
\smallskip\noindent\emph{Local expansion.}
The second $y$-derivative of $n(u)\Log(1+y/u)$ is
$O(n(u)/u^2)$ on the indicated rectangle.  From~\eqref{eq:M-factor}, the second derivative of
$\Log M_u-\delta y/2$ is $O_{\delta_{\max},H}(\delta^2\rho(u))$.
The constant term is zero, and the saddle-point equation gives exactly
\begin{equation}\label{eq:forcing}
 \partial_y\Phi_u(0,v)=-\frac{d\delta}{2\sinh(\delta u)}v
                   =-\Omega(u)\lambda(u)v.
\end{equation}
Keeping the exponential term in~\eqref{eq:exact-phase} unchanged, we
obtain~\eqref{eq:normal-form}--\eqref{eq:normal-remainder} from the preceding
second-derivative bounds and~\eqref{eq:forcing}.  For each fixed
$j\ge3$, differentiating the explicit terms in $\Phi_u$ on a slightly smaller
fixed rectangle gives
\[
 \sup |\partial_y^j\Phi_u(y,v)|\le C_{j,H,\eta}\Omega(u).
\]
This is the bound used in the uniform Taylor remainders below.  Here
$d\delta^2\rho(u)/\Omega(u)=O_{\delta_{\max}}(\rho(u))$.

\smallskip\noindent\emph{Local critical point.}
For $|y|\le (R_4+2)\lambda(u)$ and $|v|\le R_4$,
\[
 \partial_y\Phi_u(y,v)
 =-2\Omega(u)y-\Omega(u)\lambda(u)v
   +O\!\left(\Omega(u)[(u^{-1}+\rho(u))|y|+|y|^2]\right).
\]
On $|y|=(R_4+2)\lambda(u)$, the linear term satisfies
\[
 |-2\Omega(u)y-\Omega(u)\lambda(u)v|
 \ge (R_4+4)\Omega(u)\lambda(u),
\]
whereas the error is $o(\Omega(u)\lambda(u))$, uniformly in $u\ge r_m$
and $|v|\le R_4$. The linear term has its unique zero at
$y=-\lambda(u)v/2$, inside this circle. Thus, for all sufficiently large
$m$, Rouch\'e's theorem shows that
$\partial_y\Phi_u(\cdot,v)$ has exactly one zero, counted with multiplicity,
in $|y|<(R_4+2)\lambda(u)$.  This zero is simple, so the implicit function
theorem gives local analytic branches in $v$; uniqueness makes them agree
on overlaps.  At $v=0$, the exact saddle-point equation selects $y=0$.
The saddle $y_u(v)$ lies in a fixed compact subset of
$\{y:|\Im y|<\pi/4\}$, since $\lambda(u)\to0$ uniformly.

\smallskip\noindent\emph{Curvature and size of the critical value.}
At zero the curvature is
\begin{equation}\label{eq:base-curvature}
 \kappa_u(0)=2\Omega(u)+\frac{n(u)}{u^2}
              +\frac{d\delta^2}{4}\csch^2(\delta u)
          =2\Omega(u)(1+O_{\beta_+}(u^{-1})).
\end{equation}
To obtain the relative estimate~\eqref{eq:curvature-ratio}, subtract
this exact value before dividing.  Moving from $y=0$ to $y=y_u(v)$
changes $\partial_y^2\Phi_u$ by $O(\Omega(u)\lambda(u))$.  At $y=0$, the difference
$d\,\partial_y^2\Log M_u(0,v)-d\,\partial_y^2\Log M_u(0,0)$
is $O(d\delta^2\rho(u))$, hence
$O_{\delta_{\max}}(\Omega(u)\lambda(u))$ by~\eqref{eq:local-scales}.
Equations~\eqref{eq:base-curvature} and \eqref{eq:local-scales}
therefore give both \eqref{eq:curvature-coercivity} and
\eqref{eq:curvature-ratio}.  Taylor expansion using
\eqref{eq:forcing} gives $\widehat\Phi_u=O(\Omega(u)\lambda(u)^2)$.
The $v$-derivative follows either from the exact phase or by Cauchy's
estimate from $|v|\le R_4$ to $|v|\le R_3$.

\smallskip\noindent\emph{Differentiation with respect to $u$.}
Keep $d$ and $\delta$ fixed and differentiate the exact phase with
respect to $u$, at fixed $y$ and $v$.
The terms linear in $y$ and independent of $v$ cancel.  In detail,
\begin{align*}
 &\partial_u\{n(u)\Log(1+y/u)\}-\Omega(u)(e^{2y}-1)\\
 &\hspace{15mm}=\frac{d\delta^2}{2}\csch^2(\delta u)y
                       +O_{\beta_+,\delta_{\max},H}(\Omega(u)y^2),
\end{align*}
where~\eqref{eq:order-derivative} was used.  Differentiating $d\Log M_u(y,v)$ with respect to $u$ gives
\[
 \frac{d\delta^2}{2}
 \{-\csch^2(\delta u)+v\csch(\delta u)\coth(\delta u)\}y
 +O_{\beta_+,\delta_{\max},H}(\Omega(u)y^2).
\]
Consequently
\begin{equation}\label{eq:linear-cancellation}
 \partial_u\Phi_u(y,v)
 =\frac{d\delta^2}{2}v\csch(\delta u)\coth(\delta u)y
       +O_{\beta_+,\delta_{\max},H}(\Omega(u)y^2)
 =O_{\beta_+,\delta_{\max},H}(\Omega(u)[\lambda(u)|y|+|y|^2]).
\end{equation}
There is no negative power of $\delta$ in these estimates:
$\delta\coth(\delta u)\le\delta_{\max}+u^{-1}$.
At the exact saddle $\partial_y\Phi_u=0$, so differentiating
$\widehat\Phi_u(v)=\Phi_u(y_u(v),v)$ eliminates the chain-rule term involving
$\partial_u y_u$.  Substitute $y_u=O(\lambda(u))$ in
\eqref{eq:linear-cancellation} to finish~\eqref{eq:action-variation}.
The $u$-derivative bound is obtained by differentiating the exact phase before
evaluating it at the saddle; no derivative of an asymptotic remainder is used.
\end{proof}

\subsection{Uniform estimates away from the saddle point}
To obtain a uniform relative asymptotic formula and prove zero-freeness,
we must bound the tails and contour connectors relative to the contribution
from the saddle.  Outside a fixed central interval, only the real-axis
bound on $h$ is used.

Since $B_u(t,v)=C_u(t)(1+vq_u(t))$ and $C_u(t)>0$, for
$|v|\le R_4$ we have
\[
 |B_u(t,v)|\le
 \begin{cases}
 B_u(t,R_4),&0<t\le u,\\
 B_u(t,-R_4),&t\ge u.
 \end{cases}
\]
Here $q_u(t)\ge0$ for $t\le u$ and $q_u(t)\le0$ for $t\ge u$.
Hyperbolic addition gives
\begin{align*}
 B_u(t,R_4)&=4e^{-\delta u/2}\sinh(\delta u/2)\cosh(\delta t/2)
                 (1+(R_4-1)g_-(t)),\\
 B_u(t,-R_4)&=4e^{-\delta u/2}\cosh(\delta u/2)\sinh(\delta t/2)
                 (1+(R_4-1)g_+(t)),
\end{align*}
where, on their respective intervals,
\[
 g_-(t):=\frac{1-\coth(\delta u/2)\tanh(\delta t/2)}2,
 \qquad
 g_+(t):=\frac{1-\tanh(\delta u/2)\coth(\delta t/2)}2.
\]
They obey
\begin{equation}\label{eq:g-bounds}
 0\le g_\pm\le\tfrac12,\qquad
 0\le-tg_-'(t)\le\tfrac12,\qquad
 0\le tg_+'(t)\le\tfrac12.
\end{equation}
The inequalities follow from
$s\sech^2s\le\tanh s$ and $s/(\sinh s\cosh s)\le1$ for $s>0$.
At $t=u$, we have $B_u(u,R_4)=B_u(u,-R_4)=C_u(u)$.

\begin{lemma}[Uniform estimate for the real tails]\label{lem:tails}
For every prescribed $M>0$ there are constants $H_M,C_M<\infty$,
independent of $n\ge m$ and of a positive lower bound for $\delta$, such
that for all sufficiently large $m$,
\begin{equation}\label{eq:real-tails}
 \int_{\substack{t>0\\|t-u|>H_M}}
 t^{n(u)}e^{\alpha t-\gamma e^{2t}}
 |B_u(t,v)|^d|h(t)|\dd
 \le C_M e^{\Theta_u(u)-M\Omega(u)},\qquad |v|\le R_4.
\end{equation}
\end{lemma}
\begin{proof}
Set
\[
 \begin{aligned}
 W_{u,-}(t)&:=n(u)\log t+\alpha t-\gamma e^{2t}+d\log B_u(t,R_4),
 &&0<t\le u,\\
 W_{u,+}(t)&:=n(u)\log t+\alpha t-\gamma e^{2t}+d\log B_u(t,-R_4),
 &&t\ge u.
 \end{aligned}
\]
Using~\eqref{eq:g-bounds} gives
\begin{align}
 W_{u,-}'(t)&\ge
 \frac{n(u)-(R_4-1)d/2}{t}+\alpha
 +\frac{d\delta}{2}\tanh(\delta t/2)
 -\Omega(u)e^{2(t-u)},\qquad t\le u,\label{eq:left-slope}\\
 W_{u,+}'(t)&\le
 \frac{n(u)+(R_4+1)d/2}{t}+\alpha
 +\frac{d\delta}{2}-\Omega(u)e^{2(t-u)},\qquad t\ge u.
 \label{eq:right-slope}
\end{align}
Here $n(u)-(R_4-1)d/2\ge n(u)/2$.
Also the saddle-point equation and $\coth x\le1+x^{-1}$ give
\begin{equation}\label{eq:L-upper-tail}
 \Omega(u)\le(1+\beta_+/2)\frac{n(u)}u+\alpha+\frac{d\delta}{2}.
\end{equation}
For all $0<t\le u$, the first two terms on the right of
\eqref{eq:L-upper-tail} are bounded by fixed multiples of
$n(u)/(2t)+\alpha$.  To control the remaining term $d\delta/2$, use
$\tanh(\delta t/2)\ge\tanh1$ when $\delta t/2\ge1$; otherwise
$n(u)/(2t)>n(u)\delta/4\ge d\delta/(4\beta_+)$.  Hence there is a
constant $c_{\beta_+}>0$ such that
\[
 \frac{n(u)}{2t}+\alpha+
 \frac{d\delta}{2}\tanh(\delta t/2)
 \ge c_{\beta_+}\Omega(u)
\]
uniformly for $0<t\le u$.

Choose a fixed $H_0$ sufficiently large.  Equations
\eqref{eq:left-slope}--\eqref{eq:right-slope} then imply
\[
 W_{u,-}'(t)\ge\tfrac12c_{\beta_+}\Omega(u)\quad(t\le u-H_0),
 \qquad
 W_{u,+}'(t)\le-\Omega(u)\quad(t\ge u+H_0).
\]
For the second inequality, the positive terms of~\eqref{eq:right-slope}
are at most $C\Omega(u)$ by~\eqref{eq:center-bounds}, whereas
$\Omega(u)e^{2(t-u)}\ge e^{2H_0}\Omega(u)$ for $t\ge u+H_0$.
Choose $H_0$ so that $e^{2H_0}\ge C+1$.

Applying the local phase formula at $(y,v)=(-H_0,R_4)$ and
$(H_0,-R_4)$ gives
\[
 |W_{u,\pm}(u\pm H_0)-\Theta_u(u)|\le C_{H_0}\Omega(u).
\]
Choose $H_M:=H_0+2(C_{H_0}+M+1)/c_{\beta_+}$, enlarged if necessary
for the right tail.  Integrating the two derivative bounds gives
\[
 W_{u,-}(u-H_M),\ W_{u,+}(u+H_M)
 \le \Theta_u(u)-(M+1)\Omega(u).
\]
Integrating $e^{W_{u,-}}$ on $(0,u-H_M)$ and $e^{W_{u,+}}$ on
$(u+H_M,\infty)$ gives the respective upper bounds
\[
 \frac{2e^{W_{u,-}(u-H_M)}}{c_{\beta_+}\Omega(u)},
 \qquad
 \frac{e^{W_{u,+}(u+H_M)}}{\Omega(u)}.
\]
The real-axis upper bound on $h$ completes~\eqref{eq:real-tails}.
All intervals lie in $(0,\infty)$ for all sufficiently large $m$,
since $u\ge r_m\to\infty$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:packet}]
\smallskip\noindent\emph{Step 1: finite contour deformation.}
Choose a fixed $H\ge H_1$, where $H_1$ is given by
Lemma~\ref{lem:tails} with $M=1$.  Split the positive real
axis at $u-H$ and $u+H$.  Only this finite middle segment is deformed,
to
\[
 u+y_u(v)+[-H,H],
\]
with connectors $u\pm H+s y_u(v)$, $0\le s\le1$.
Since $y_u=O(\lambda(u))=o(1)$, these contours lie in a fixed closed
substrip of $\{t:|\Im t|<\pi/4\}$; since $u\ge r_m\to\infty$, they also
lie in the right half-plane.  The factor
$t^{n(u)}=\exp(n(u)\Log t)$ uses one right-half-plane branch.
For $t=u+y$, we have $B_u(t,v)=C_u(u)M_u(y,v)$, with $C_u(u)>0$.
The factorization following~\eqref{eq:M-factor} gives
$M_u(y,v)=e^{\delta y/2}\{1+O(\rho(u))\}$ uniformly on a fixed rectangle
in the $y$-plane that contains the contour and its connectors after the
translation $y=t-u$. Since $\rho(u)\le\rho_m\to0$, $B_u$ is nonzero on the
contour and its connectors for all sufficiently large $m$.  No logarithmic branch on the
real tails away from the saddle interval is needed, and no contour is moved at infinity.

\smallskip\noindent\emph{Step 2: tails and connectors.}
Put $\psi(y):=y-(e^{2y}-1)/2$.  On every fixed central rectangle,
\begin{equation}\label{eq:phase-C2}
 \frac{\Phi_u(y,v)}{\Omega(u)}=\psi(y)+o(1)
\end{equation}
with two $y$-derivatives, uniformly over the indicated parameters.
This follows from Lemma~\ref{lem:local}, $\lambda(u)\le2\rho(u)\to0$,
and $u^{-1}+\rho(u)\to0$.  At the two real points $\pm H$, $\psi$ is
strictly negative.  Since
$y_u(v)=o(1)$ uniformly, each connector remains in a fixed neighborhood of
$y=\pm H$, where $\Re\psi<0$.  Equation~\eqref{eq:phase-C2} gives
$\Re\Phi_u(y,v)\le-c_H\Omega(u)$ on the connectors.  Since
$|\widehat\Phi_u(v)|=O(\Omega(u)\lambda(u)^2)=o(\Omega(u))$,
decreasing $c_H$ if necessary gives
$\Re\{\Phi_u(y,v)-\widehat\Phi_u(v)\}\le-c_H\Omega(u)$ there.
The amplitude is uniformly bounded on the connectors by
\eqref{eq:amplitude}.  Let $\Gamma_{u,v}^{\pm}$ denote the two connector
segments.  Their lengths are $|y_u(v)|=O(\lambda(u))$, hence uniformly
bounded.  Together with the preceding exponential bound, this gives
\begin{equation}\label{eq:connector-loss}
 \sum_{\pm}\int_{\Gamma_{u,v}^{\pm}}
 |t^{n(u)}\mathcal K(t)B_u(t,v)^d|\,|dt|
 \le C e^{\Theta_u(u)+\Re\widehat\Phi_u(v)-c_H\Omega(u)},
 \qquad |v|\le R_3.
\end{equation}
Lemma~\ref{lem:tails} with $M=1$, together with
$\Re\widehat\Phi_u(v)=o(\Omega(u))$, gives the following bound after
decreasing $c_H$ to at most $1/2$:
\begin{equation}\label{eq:tail-relative-loss}
 \int_{\substack{t>0\\|t-u|>H}}|t^{n(u)}\mathcal K(t)B_u(t,v)^d|\,dt
 \le C e^{\Theta_u(u)+\Re\widehat\Phi_u(v)-c_H\Omega(u)}.
\end{equation}
\smallskip\noindent\emph{Step 3: local Gaussian approximation.}
We next estimate
$\Re\{\Phi_u(y_u(v)+s,v)-\widehat\Phi_u(v)\}$ for real $s\in[-H,H]$.
Define
\[
 \Delta_u(s,v):=\Phi_u(y_u(v)+s,v)-\Phi_u(y_u(v),v)-\Omega(u)\psi(s).
\]
Because $y_u(v)$ is the saddle and $\psi'(0)=0$,
$\Delta_u(0,v)=\partial_s\Delta_u(0,v)=0$.
By~\eqref{eq:normal-form},
\[
\begin{aligned}
 \partial_s^2\Delta_u(s,v)
 ={}&-2\Omega(u)e^{2s}(e^{2y_u(v)}-1)\\
 &+\partial_y^2\mathcal E_u(y_u(v)+s,v).
\end{aligned}
\]
Since $y_u(v)=O(\lambda(u))$ and $\lambda(u)\le2\rho(u)$,
equations~\eqref{eq:center-bounds}, \eqref{eq:V-bound},
and~\eqref{eq:normal-remainder} give
\[
 |\partial_s^2\Delta_u(s,v)|
 \le C_H\Omega(u)(u^{-1}+\rho(u)).
\]
Twice integrating in real $s$ yields
$|\Delta_u(s,v)|\le C_H\Omega(u)(u^{-1}+\rho(u))s^2$.
Since $-\psi(s)/s^2$ extends continuously to $s=0$ with value $1$
and is positive on $[-H,H]$, it has a positive minimum there.  Hence,
for all sufficiently large $m$,
\begin{equation}\label{eq:horizontal-loss}
 \Re\{\Phi_u(y_u(v)+s,v)-\widehat\Phi_u(v)\}
 \le-c_H\Omega(u)s^2\qquad(|s|\le H).
\end{equation}
Thus the exponential factor has Gaussian decay along the horizontal contour
relative to $e^{\widehat\Phi_u(v)}$, even when
$e^{\Re\widehat\Phi_u(v)}$ is small.

Choose a fixed $a\in(0,H)$, independent of the parameters, small enough for
the following Taylor estimate.  On $|s|\le a$,
\[
 \Phi_u(y_u(v)+s,v)=\widehat\Phi_u(v)-\kappa_u(v)s^2/2+R_u(s,v),
 \qquad |R_u(s,v)|\le C\Omega(u)|s|^3.
\]
On the same interval, \eqref{eq:amplitude} gives
\[
 \frac{h(u+y_u(v)+s)}{h(u+y_u(v))}=1+O(\Omega(u)^{-1}),
\]
so in the local Gaussian approximation we replace
$h(u+y_u(v)+s)$ by $h(u+y_u(v))$.  By~\eqref{eq:curvature-coercivity}, after shrinking the fixed interval if
necessary, $|R_u(s,v)|\le\frac14\Re\kappa_u(v)s^2$.
Applying $|e^z-1|\le |z|e^{|z|}$ gives
\[
 \int_{-a}^{a}
 \left|e^{-\kappa_u(v)s^2/2}(e^{R_u(s,v)}-1)\right|\,ds
 \le C\Omega(u)\int_{\mathbb R}|s|^3e^{-c\Omega(u)s^2}\,ds
 \le C\Omega(u)^{-1}.
\]
On the other hand,
\[
 \left|\left(\frac{2\pi}{\kappa_u(v)}\right)^{1/2}\right|
 \asymp\Omega(u)^{-1/2}.
\]
Thus the Gaussian approximation has relative error
$O(\Omega(u)^{-1/2})$. The square root is the analytic branch
positive at $v=0$. By~\eqref{eq:horizontal-loss}, the integral over
$a\le |s|\le H$ is exponentially smaller in modulus than the leading
Gaussian term. Hence
\begin{align}\label{eq:local-gaussian}
 &\int_{-H}^{H}(u+y_u(v)+s)^{n(u)}\mathcal K(u+y_u(v)+s)\notag\\
 &\qquad\times B_u(u+y_u(v)+s,v)^d\,\mathrm ds\notag\\
 &\quad=c_0 e^{\Theta_u(u)+\widehat\Phi_u(v)}h(u+y_u(v))
   \left(\frac{2\pi}{\kappa_u(v)}\right)^{1/2}
   \{1+O(\Omega(u)^{-1/2})\}.
\end{align}
The error is uniform on $|v|\le R_3$.  By~\eqref{eq:amplitude} and~\eqref{eq:curvature-coercivity}, the modulus
of the displayed leading factor is comparable to
$e^{\Theta_u(u)+\Re\widehat\Phi_u(v)}\Omega(u)^{-1/2}$, uniformly in
the stated parameter range.

\smallskip\noindent\emph{Step 4: normalization and zero-freeness.}
By~\eqref{eq:connector-loss}, \eqref{eq:tail-relative-loss}, and
\eqref{eq:local-gaussian}, the tails and connectors contribute a relative error
\[
 O\left(\Omega(u)^{1/2}e^{-c_H\Omega(u)}\right)
 =o\left(\Omega(u)^{-1/2}\right).
\]
Combining the local integral, tails and connectors
therefore gives, on $|v|\le R_3$,
\begin{equation}\label{eq:raw-packet}
 \int_0^\infty t^{n(u)}\mathcal K(t)B_u(t,v)^d\dd
 =c_0 e^{\Theta_u(u)+\widehat\Phi_u(v)}h(u+y_u(v))
   \left(\frac{2\pi}{\kappa_u(v)}\right)^{1/2}
   \{1+O(\Omega(u)^{-1/2})\}.
\end{equation}
The leading factor on the right-hand side of~\eqref{eq:raw-packet}
is analytic and nonzero: the exponential factor never
vanishes; $h(u+y_u(v))=1+O(e^{-2u})$ is nonzero for large $u$; and
$\Re\kappa_u(v)\ge c\Omega(u)>0$ gives an analytic, nonvanishing square-root
branch on the fixed disk. The quotient of the integral by this factor is
analytic and, by~\eqref{eq:raw-packet}, has distance less than $1/2$ from
$1$ for all sufficiently large $m$. Thus
$J_{n(u)}^{[u]}(v)\ne0$ for $|v|\le R_3$.
Divide~\eqref{eq:raw-packet} by its value at zero and take the uniquely
normalized analytic logarithm.  By~\eqref{eq:amplitude} and $y_u(0)=0$,
\[
 \log\frac{h(u+y_u(v))}{h(u)}=O(\Omega(u)^{-1}),
\]
which is absorbed by the error in~\eqref{eq:packet-log}.  The resulting
logarithmic remainder is analytic and $O(\Omega(u)^{-1/2})$ on
$|v|\le R_3$.  Cauchy's estimates therefore give the same bound for each
fixed number of its $v$-derivatives on $|v|\le R_2$, as asserted in
Proposition~\ref{prop:packet}.
\end{proof}

The dependence on $n$ and $\delta$ is controlled by $d\le\beta_+n$,
\eqref{eq:center-bounds}--\eqref{eq:V-bound}, and
$\delta\coth(\delta u)\le\delta_{\max}+u^{-1}$, with the strips and disks
fixed. The error bounds are therefore uniform in $n\ge m$ and require no
positive lower bound for $\delta$.

\subsection{Proof of the change-of-coordinate estimate}
\begin{proof}[Proof of Proposition~\ref{prop:transport}]
Write $r:=r_m$ and $u:=r_n$, as in Section~\ref{sec:transport}.
Insert~\eqref{eq:packet-log} into~\eqref{eq:log-transport}.
The logarithmic terms involving $\kappa_u$ and $\kappa_r$ are
$O(\lambda(r_m))$ by~\eqref{eq:curvature-ratio}, since $\lambda$ is decreasing.
Each remainder from~\eqref{eq:packet-log} is
$O(\Omega(r_m)^{-1/2})$, since $u\ge r_m$ and $\Omega$ is increasing.
The remaining difference of critical values is
\begin{equation}\label{eq:action-decomposition}
\begin{aligned}
 &\widehat\Phi_u(b_\chi(v))-\widehat\Phi_u(-\chi)-\widehat\Phi_r(v)\\
 &\quad=[\widehat\Phi_u(b_\chi(v))-\widehat\Phi_r(b_\chi(v))]
 +[\widehat\Phi_r(b_\chi(v))-\widehat\Phi_r(v)]-\widehat\Phi_u(-\chi).
\end{aligned}
\end{equation}
Holding $b_\chi(v)$ fixed, equations~\eqref{eq:action-variation}
and~\eqref{eq:V-decay} bound the first bracket by
\[
 C\int_r^u\Omega(t)\lambda(t)^2\,\mathrm dt
 \le C\Omega(r)\lambda(r)^2\min(u-r,1).
\]
Also
\begin{equation}\label{eq:chi-displacement}
 \chi=
 \frac{\rho(r)(1-e^{-\delta(u-r)})}{1-\rho(r)^2e^{-\delta(u-r)}}
 \le C_{\delta_{\max}}\min(u-r,1),\qquad
 \sup_{|v|\le R_1}|b_\chi(v)-v|\le C\chi.
\end{equation}
Since $v,b_\chi(v),-\chi,0$ lie in $|w|\le R_2$
and $\widehat\Phi_u(0)=0$, equations~\eqref{eq:action-variation},
\eqref{eq:V-decay}, and~\eqref{eq:chi-displacement} give
\[
\begin{aligned}
 &|\widehat\Phi_r(b_\chi(v))-\widehat\Phi_r(v)|
 +|\widehat\Phi_u(-\chi)|\\
 &\quad\le C\chi\Omega(r)\lambda(r)^2\\
 &\quad\le C\Omega(r)\lambda(r)^2\min(u-r,1).
\end{aligned}
\]
Together with the preceding bounds, this proves~\eqref{eq:transport-error}.
Cauchy's estimate from the disk
of radius $R_1$ to each fixed smaller concentric closed disk gives the
derivative version.
\end{proof}

\section{Varying the sampling degree and preserving real-rootedness}\label{app:comparisons}
\enlargethispage{2\baselineskip}

The pencil obtained from consecutive odd sampling degrees differs from
\eqref{eq:physical-pencil}. We also show that, for
$A\in\R_{\ge0}[w]\setminus\{0\}$, the operator $A(\partial_u^2)$ preserves
real-rootedness for every real-rooted polynomial if and only if $A$ is a
monomial.

\subsection{Consecutive odd sampling degrees versus derivative orders}
The paper \cite{JinJacobiEndpoint2026} varies the odd sampling degree.  For
the comparison below, fix an even or odd entire function $H$ that is real on
the real axis, and fix $\delta>0$. Write
\[
 B_d[H](z):=P_{d,0,\delta}[H](z).
\]
Put $\sigma:=1$ when $H$ is even and $\sigma:=-1$ when $H$ is odd. Since
$H(-u)=\sigma H(u)$, for an integer $q\ge0$ the real-coefficient polynomial
$B_{2q+1}[H]$ satisfies
\[
 z^{2q+1}B_{2q+1}[H](1/z)=\sigma B_{2q+1}[H](z),
\]
where reversal is taken with respect to the prescribed degree $2q+1$.
It is therefore divisible by $z+\sigma$.  After division by
$z^q(z+\sigma)$, the resulting real Laurent polynomial is invariant under
$z\mapsto z^{-1}$. Every real Laurent polynomial invariant under
$z\mapsto z^{-1}$ is a polynomial in $z+z^{-1}$. This follows by pairing
the terms with exponents $j$ and $-j$ and using, for $j\ge1$,
\[
 z^{j+1}+z^{-(j+1)}
 =(z+z^{-1})(z^j+z^{-j})-(z^{j-1}+z^{-(j-1)}).
\]
The representation is unique because a nonzero polynomial of degree $r$
in $z+z^{-1}$ has a nonzero coefficient of $z^r$. Thus
\[
 B_{2q+1}[H](z)=z^q(z+\sigma)C_q(z+z^{-1}),
 \qquad C_q\in\R[x],
\]
where $C_q$ is either zero or has degree at most $q$.
Substituting $x=z+z^{-1}$ in the pencil $C_{q+1}(x)+\tau C_q(x)$
and multiplying by $z^{q+1}(z+\sigma)$ gives
\[
 B_{2q+3}[H](z)+\tau zB_{2q+1}[H](z)
 =z^{q+1}(z+\sigma)
  \{C_{q+1}(z+z^{-1})+\tau C_q(z+z^{-1})\}.
\]
Thus that paper varies the sampling degree, whereas here the sampling degree
and spacing are fixed during each comparison and the derivative order varies.
Each root $x$ of a nonzero quotient polynomial corresponds to the two
nonzero solutions, counted with multiplicity, of
\[
 z^2-xz+1=0.
\]
If $C_q\ne0$ has degree $r<q$, then $B_{2q+1}[H]$ also has a zero of
multiplicity $q-r$ at $z=0$.
For real $x$, these roots lie on $\T$ exactly when $x\in[-2,2]$;
for $|x|>2$ they form a real reciprocal pair. At $x=\pm2$ they coalesce
at $z=\pm1$. Thus real-rootedness of $C_q$ alone does not ensure that
the corresponding roots lie on $\T$. The common Cayley transformation
for~\eqref{eq:physical-pencil} identifies $\T$ with
$\mathbb{RP}^1$ and preserves multiplicities. With the prescribed
degree $d$ retained, a member of that pencil has $d$ zeros on $\T$
if and only if its transformed binary form has $d$ real projective
zeros, in both cases counted with multiplicity.

\subsection{Universal real-rootedness preservation}
The linear combination in~\eqref{eq:positive-filter-intro} can be written
as
\[
 P_{m,A}=P_{d_m,m,\delta_m}[A(\partial_u^2)F].
\]
\begin{proposition}[Universal real-rootedness preservation forces \texorpdfstring{$A$}{A} to be a monomial]
\label{prop:nonuniversal-filter}
Let $A(w)\in\R_{\ge0}[w]\setminus\{0\}$.  Under the zero-polynomial convention
used throughout the paper, the constant-coefficient operator
$A(\partial_u^2)$ preserves real-rootedness of every real-rooted polynomial if
and only if $A(w)=cw^{r_0}$ for some $c>0$ and
$r_0\in\mathbb Z_{\ge0}$.
\end{proposition}
\begin{proof}
If $A(w)=cw^{r_0}$, then
$A(\partial_u^2)=c\partial_u^{2r_0}$ preserves real-rootedness by repeated
application of Rolle's theorem.  Conversely, suppose that $A$ is not a monomial.
Write
\[
 A(w)=\sum_{j=r}^{s}a_jw^j,
 \qquad a_r a_s>0,\qquad r<s.
\]
The real-rooted polynomial $u^{2s}$ is sent to
\[
 A(\partial_u^2)u^{2s}
 =\sum_{j=r}^{s}a_j\frac{(2s)!}{(2s-2j)!}u^{2s-2j}.
\]
This is a nonconstant even polynomial with positive constant term and all
coefficients nonnegative.  It is therefore positive on the real axis and has
no real zero, so it has nonreal zeros.  Hence $A(\partial_u^2)$ does not
preserve real-rootedness for arbitrary input polynomials.
\end{proof}

\end{document}